\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=25mm,bottom=25mm,headheight=22pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,xcolor,titlesec,fancyhdr}
\usepackage{hyperref}
\definecolor{teal}{HTML}{00665E}
\definecolor{ink}{HTML}{152F48}
\definecolor{muted}{HTML}{435970}
\definecolor{mist}{HTML}{EDF6F5}
\definecolor{rulecolor}{HTML}{B5CECF}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,pdftitle={Ordinary permanental dominance by exchange and Gaussian dilution},pdfauthor={Junkun Huang},bookmarksnumbered=true}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecolor}\leaders\hrule height .5pt\hfill}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\color{teal}\thesection}{.6em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{teal}}{\thesubsection}{.6em}{}
\titlespacing{\section}{0pt}{1.4em}{.42em}
\titlespacing{\subsection}{0pt}{1em}{.22em}
\newcommand{\lead}[1]{\par\smallskip{\sffamily\bfseries\color{teal}#1}\enspace}
\newcommand{\panel}[1]{\par\smallskip\noindent\begingroup\setlength{\fboxsep}{10pt}\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}#1}}\endgroup\par\smallskip}
\newcommand{\E}{\mathbb E}

\newcommand{\C}{\mathbb C}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Pl}{\operatorname{Pl}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\fall}[2]{(#1)_{\downarrow #2}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\V}{\mathcal V}
\newcommand{\I}{\mathrm I}
\newcommand{\dd}{\,\mathrm d}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\numberwithin{equation}{section}
\allowdisplaybreaks
\begin{document}
\thispagestyle{empty}
\phantomsection\pdfbookmark[1]{Main theorem and proof strategy}{opening}
{\sffamily\bfseries\color{teal}RESEARCH MANUSCRIPT\hfill ORIGINAL DRAFT 12 DECEMBER 2026}\par\vspace{3pt}
{\color{rulecolor}\hrule height .7pt}
\vspace{1.25em}
{\sffamily\bfseries\color{ink}\fontsize{25}{30}\selectfont Ordinary permanental dominance\par}
{\sffamily\large\color{muted}A hand proof by exchange and Gaussian dilution\par}
\vspace{.35em}
{\sffamily\bfseries\color{ink}Junkun Huang}\quad
{\small\href{https://orcid.org/0009-0006-8411-6335}{ORCID 0009-0006-8411-6335}}\par
\medskip

\panel{\textbf{Main theorem.} Let $A$ be an $n\times n$ complex Hermitian positive semidefinite matrix, $n\ge1$. Let $\lambda\vdash n$ and let $\chi^\lambda$ be the ordinary irreducible character of $S_n$ of degree $f^\lambda=\chi^\lambda(1)$. Then
\[
 D_\lambda(A):=\sum_{\pi\in S_n}\frac{\chi^\lambda(\pi)}{f^\lambda}
               \prod_{i=1}^n A_{i,\pi(i)}
 \ \le\ \per A .
\]
This is the ordinary form of Lieb's permanental dominance conjecture. For a nontrivial character the inequality is strict if all diagonal entries are positive and some off-diagonal entry is nonzero.}

\lead{Strategy.} A zero diagonal entry makes a whole row zero. Otherwise positive diagonal rescaling reduces the problem to a unit Gram $A=V^*V$. If a violation exists, choose a violating diagram of least height at this same matrix. Two tensor comparisons force the diagram to contain the square of its height and limit the length of its first row. We then compare the two sides through the same scaled Gram matrix.

\lead{The matrix side.} Choose $0<t_i\le1$ so that $V\diag(t_i)V^*$ has norm at most $5.2$, minimizing $L=-\sum_i\log t_i$. Write $F$ for the off-diagonal part of the rescaled Gram and $E=\Tr F^2$. We prove
\[
 D_\lambda(A)\le e^L D_\lambda(\I+F),\qquad
 \log\per A-L\ge\max\{.055 E,\ .225 E-.455n\}.
\]
The linear term at the origin comes from retaining the shared Gaussian direction in a derivative projection. The second term in the maximum controls large $E$.

\lead{The character side.} For $\psi_\lambda=\chi^\lambda/f^\lambda$, dilution on matrix entries has the same character multipliers as restriction followed by randomized Plancherel growth. We use the diagonal of this operator. It measures the squared traces needed after applying Cauchy--Schwarz to disjoint cycles. Following a single label gives an exact second-moment recursion. Later in the growth process the boxes outside the square supply a second bound. A comparison of products joins the bounds without assuming that successive errors have the same sign.

\lead{Conclusion.} For every remaining shape, the cycle expansion of $D_\lambda(\I+F)$ is bounded by a polynomial in $E$ with nonnegative coefficients. It lies below $e^{.055E}$ up to $E=2.7n$. Above that point, the degree bound $n/2$ lets the second permanent bound take over. This rules out the chosen violation in every order.

\lead{Verification.} The argument uses elementary scalar inequalities and no enumeration of partitions or orders. A separate Lean~4 formalization proves the unrestricted statement. The prose and its calculations remain open to independent review.
\clearpage
\phantomsection\pdfbookmark[1]{Reading guide}{guide}
\begingroup\small\setlength{\parskip}{.23em}\tableofcontents

\lead{Reading order.} Sections 1--3 explain the duality and the two conditional laws that arise from it. Sections 4--5 can be read independently. For the shape argument read Appendices A and B, then Section 8 and Appendix C. Sections 6--7 supply estimates for Section 9. The two branches of the proof meet in Sections 10--11. Corollaries \ref{cor:full} and \ref{cor:equality} on page \pageref{cor:full} give the final deduction and classify equality.

\lead{Why the matrix matters.} Positivity of formal character coefficients alone does not give the derivative projection of Theorem \ref{th:gauss}, the bound on the rank of a reduced symmetric product used in \eqref{eq:contraction}, or the disjoint-edge estimate \eqref{eq:matching}. Each of these statements uses the underlying Gram vectors. The return kernel acts on character data, and the proof uses its forward smoothing action throughout.

\lead{Conventions.} Diagrams are drawn in English convention, with content equal to column minus row. We write $f^{\lambda/\eta}$ for the number of standard tableaux of a skew diagram, zero for an impossible inclusion. Write $\fall xj$ and $x^{\overline j}$ for falling and rising products of length $j$, respectively. Empty products are one. All logarithms are natural. Finite decimals used as bounds are exact rationals. Section \ref{sec:matrix} gives explicit series with remainder bounds for the scalar arithmetic.

\lead{Provenance.} This paper continues the project recorded in the \href{https://github.com/Saigyukari/ordinary-lieb-dominance/blob/1615f7eca42aa1e7c36a53863fb3c9040259b03b/milestones/lieb_completion_draft.pdf}{December 11 computer-assisted draft}. It develops the growth identity, filtered tensor comparisons, Gaussian interpolation, exclusion estimate and two-color bound from the subsequent working notes. All arguments from those notes used here are included. The \href{https://github.com/Saigyukari/ordinary-lieb-dominance/blob/v0.1.0/physics_of_dilution.pdf}{physics companion} explains the motivation. Standard representation-theoretic facts used below include Young's branching and orthogonal forms, the hook and hook-content formulas, Schur--Weyl duality and the Pieri and Littlewood--Richardson rules.
\lead{Use of AI.} The author directed the project and suggested the physical interpretation of information loss. ChatGPT and OpenAI Codex contributed substantially to the mathematical arguments, manuscript preparation, Lean formalization and testing. The \href{https://github.com/Saigyukari/ordinary-lieb-dominance/tree/v0.1.0}{public Lean sources} include the theorems and axiom audits. The formal checks cover the Lean statements. The exposition and physical interpretation remain open to review.
\par\endgroup
\clearpage
\section{What growth actually preserves}
Give level $n$ of the Young graph probability $\Pl_n(\lambda)=(f^\lambda)^2/n!$.
For a partition $\mu$ without parts of size one put $k=|\mu|$, $z_\mu=\prod_j j^{m_j}m_j!$, and
\[
 X_\mu^{(n)}(\lambda)=\sqrt{\fall nk/z_\mu}\,\psi_\lambda(\mu,1^{n-k}).
\]
Here and below $\psi_\lambda=\chi^\lambda/f^\lambda$. The empty partition is included. Column orthogonality gives an orthonormal basis as $k\le n$ varies. For $n\le N$, let $T_{n,N}$ take a function on level $n$ to its conditional average at an endpoint on level $N$. Its kernel from $\Lambda$ to $\lambda$ is $f^\lambda f^{\Lambda/\lambda}/f^\Lambda$. Its Hilbert adjoint takes the average under Plancherel growth from $\lambda$ to $\Lambda$. Restriction of the character proves
\begin{equation}
 T_{n,N}X_\mu^{(n)}
   =\sqrt{\fall nk/\fall Nk}\ X_\mu^{(N)} .
\end{equation}
For $0<u\le1$, set $\Pr(N=n+r)=\binom{n+r}n u^{n+1}(1-u)^r$, $r\ge0$. Then
\[
 \E\,\frac{\fall nk}{\fall Nk}
 =u^{n+1}\sum_{r\ge0}\binom{n-k+r}{n-k}(1-u)^r=u^k.
\]
In particular the operator $Q_u=\E T_{n,N}^*T_{n,N}$ has the following two other forms for $n\ge1$,
\begin{equation}\label{eq:semigroup}
 Q_u=\E_{m\sim{\rm Bin}(n,u)} T_{m,n}T_{m,n}^*
   =\exp\{n\log(1/u)(K-\I)\},\qquad K=T_{n-1,n}T_{n-1,n}^* .
\end{equation}
Indeed the first expression has multipliers $\E\fall mk/\fall nk=u^k$, taking zero if $m<k$. The one-step kernel $K$ has multipliers $1-k/n$. At zero take the limit. In particular $Q_u Q_v=Q_{uv}$.

For a unit-diagonal matrix $A$, if $g_A(\lambda)=D_\lambda(A)$, the expansion by cycle type gives
\begin{align}
 (Q_ug_A)(\lambda)&=D_\lambda(\I+u(A-\I)),\\
 Q_u(\lambda,\lambda)/\Pl_n(\lambda)
 &=\sum_{\pi\in S_n}u^{|\supp\pi|}|\psi_\lambda(\pi)|^2
   =\V_\lambda(u)=\E_{m\sim{\rm Bin}(n,u)}R_m,\label{eq:V}\\
 R_m&=\sum_{\pi\in S_m}|\psi_\lambda(\pi)|^2
     =\frac{m!}{(f^\lambda)^2}\sum_{|\eta|=m}(f^{\lambda/\eta})^2.\notag
\end{align}
The last equality follows by restriction and row orthogonality. Thus dilution gives access to a return probability. In particular the spectral information is completely invertible for positive $u$, but the inverse need not preserve order. Already for $n=2$ it has a negative off-diagonal entry $(1-u^{-2})/2$ for $0<u<1$.

\section{An exact step for a marked label}
Fix $\lambda\vdash n$ throughout. In the representation $[\lambda]$, write $(ij)$ also for the operator of a transposition, and set
\[
 Z_j=\sum_{i\ne j}(ij),\qquad \delta=\tau(Z_j)
   =\frac{2}{n}\sum_{e\in\lambda}c(e),
\]
where $\tau$ is normalized trace and $c(e)$ is column minus row. In a branching order ending in $j$ the spectrum of $Z_j$ consists of the removable contents of $\lambda$. For any real function $f$ on these contents, write $f_*=\tau f(Z_j)$. By conjugacy and irreducibility,
\begin{equation}
 \sum_{j=1}^n f(Z_j)=n f_* \I. \label{eq:total}
\end{equation}
The same identity for indicators will keep track of the whole conditional distribution.

Fix $1\le r<n$, $N=n-r$, and $\xi\subseteq\lambda$ of size $r$. Let $b$ run over removable contents of $\xi$ and $a$ over addable contents. Use
\[
 q_b=\frac{f^{\xi-b}}{f^\xi},\quad l_b=r q_b,\quad
 p^0_a=\frac{f^{\xi+a}}{(r+1)f^\xi},\quad
 p_a=\frac{f^{\lambda/(\xi+a)}}{f^{\lambda/\xi}},\quad
 W_a=\frac{Np_a}{p^0_a}.
\]
An impossible extension has $p_a=W_a=0$. An overline denotes the $q$-average at fixed $\xi$.

For the last observed label $j=r$ put $J_j=\sum_{i<r}(ij)$ and $Y_j=Z_j-J_j$. Compress $f(Z_j)$ to type $\xi$ and take normalized partial trace over its multiplicity space in $[\lambda]$. The resulting endomorphism on $[\xi]$ commutes with $S_{r-1}$ and has scalar $f_b$ on $[\xi-b]$. Use a prime for the analogous scalar at size $r+1$, new shape $\xi+a$ and marked label $r+1$. Write
\begin{align*}
 d_b&=\widehat{Z_j},& v_b&=\widehat{Z_j^2},&
       \sigma_b^2&=v_b-d_b^2,\\
 y_b&=d_b-b=\widehat{Y_j},&
 B_b&=\widehat{Y_j^2}=\sigma_b^2+y_b^2,&
 A_{f,b}&=\widehat{f(Z_j)Y_j}.
\end{align*}
Here a hat denotes the scalar just described. If $P$ is the branch projection then $J_jP=PJ_j=bP$. Thus $J_j$ at either end of a compressed product can be replaced by $b$. This justifies the expansion of $B_b$ without commuting $Z_j$ and $J_j$. In particular $A_{Z,b}=\sigma_b^2+d_b y_b$. Values at impossible extensions may be set to zero whenever multiplied by $W_a$.

\begin{thm}[One step with a marked observable]\label{th:step}
Define
\[
 F_f=\frac{nf_*-r\overline f}{N},\qquad
 F_y=\frac{n\delta-r(\overline d+\overline y)}{N},
 \qquad A_{y,b}=B_b-N .
\]
The following formulas hold pointwise in $\xi$, including the case of $y$ in place of $f$,
\begin{align}
 W_a f'_a &=N F_f+\sum_b \frac{l_b A_{f,b}}{a-b},\label{eq:master}\\
 \sum_a p^0_a W_a^2 f'_a g'_a
 &= N^2F_f F_g+\sum_b l_b A_{f,b}A_{g,b}. \label{eq:parseval}
\end{align}
For the constant function one, $F_1=1$, $A_{1,b}=y_b$.
\end{thm}

\begin{proof}
Here is a trace proof of the interpolation needed for both identities. Put $K_b(a)=1/(a-b)$, $s=(r,r+1)$, and let $P$ project onto a fixed pair of consecutive edges with contents $b,a$. The identity $sJ_{r+1}=J_rs+\I$ gives
\[
 (a-b)PsP=P.
\]
In the regular representation of $S_{r+1}$, conditional on the first edge, the second edge has law $p^0$. The conditional trace of $s$ is zero, since the first edge projection is supported on $S_r$ and multiplication by $s$ cannot give the identity. Conversely, conditional on the second edge the first has law $q$. Averaging the last exchange over its $r$ possible partners gives $J_{r+1}/r$. Consequently
\[
 \sum_a p_a^0 K_b(a)=0,\qquad
 \sum_b l_b K_b(a)=a .
\]
For distinct $a,a'$ subtract the second relation at those points and divide by $a-a'$. This gives $1+\sum_b l_b K_b(a)K_b(a')=0$. The average of this expression in $a'$ is one by the first relation, so its diagonal is $1/p_a^0$. The matrix with rows $\sqrt{p_a^0}(1,(\sqrt{l_b}K_b(a))_b)$ thus has orthonormal rows. It is square, since there is one more addable corner than removable corners, and its columns are orthonormal too. In particular the Plancherel step has mean zero and second moment $\sum_b l_b=r$.

To compute the constant coefficient take the normalized trace conditional on $\xi$. All $N$ unobserved labels are equivalent. Equation \eqref{eq:total} gives $\sum_a p_a f'_a=F_f$. For the coefficient at $b$ take the conditional trace on the branch $\xi-b\nearrow\xi$. The last adjacent swap $(j,r+1)$ on the branch followed by $a$ has diagonal $1/(a-b)$. In the trace against $f(Z_{r+1})$ the switched tableau makes no contribution, since $f(Z_{r+1})$ commutes with $S_r$ and the switch changes its intermediate type. Thus the trace of $(j,r+1)f(Z_{r+1})$ on this branch is $\sum_a p_a f'_a/(a-b)$. On the other hand
\[
 (j,i) f(Z_i)=f(Z_j)(j,i).
\]
Averaging $i$ over the $N$ unobserved labels gives $A_{f,b}/N$. This computes every coefficient, proving \eqref{eq:master} for terminal observables.

For $y'_a=d'_a-a$ subtract $aW_a$ from the relation for $d'_a$. Use $a=\sum_b l_b/(a-b)$ and $a/(a-b)=1+b/(a-b)$. The constant becomes $NF_Z-r\overline y$ and the remaining coefficients use $A_{Z,b}-b y_b-N=B_b-N$. Finally \eqref{eq:parseval} follows by orthonormality.
\end{proof}

Let $\E_r$ denote expectation over $\xi$ with probability proportional to $(f^{\lambda/\xi})^2$, followed by $q_b$. Put $x_r=R_{r+1}/R_r-1$ for $0\le r<n$. Write $Z_r^*=\sum_{|\xi|=r}(f^{\lambda/\xi})^2$. The change from an ordinary step to the downward edge law is
\[
 \frac{(f^{\lambda/\xi})^2}{Z_r^*}\,p_a^0
       \frac{W_a^2}{N^2(1+x_r)}
  =\frac{(f^{\lambda/(\xi+a)})^2}{Z_{r+1}^*}\,
       \frac{f^\xi}{f^{\xi+a}},
 \qquad 1+x_r=(r+1)Z_{r+1}^*/Z_r^* .
\]
Apply \eqref{eq:parseval} to the observables $1,y,Z-\delta$ to get
\begin{align}
 N^2 x_r &= r\E_r y_b^2,\label{eq:xr}\\
 (1+x_r)\E_{r+1} (y'_a)^2
    &= \E_r F_y^2+\frac r{N^2}\E_r (B_b-N)^2,\label{eq:second}\\
 (1+x_r)\E_{r+1}(d'_a-\delta)^2
    &=\frac{r^2}{N^2}\E_r(\overline d-\delta)^2
      +\frac r{N^2}\E_r\big(\sigma_b^2+(d_b-\delta)y_b\big)^2.\label{eq:centered}
\end{align}
Here \eqref{eq:xr} also holds at $r=0$ with right side zero. At size one $y=d=\delta$. When $r+1<n$, \eqref{eq:second} and \eqref{eq:xr} give a two-step formula for the very ratios in \eqref{eq:V}. The first term in \eqref{eq:second} comes from fixing the marked label. In the other term the subtraction of $N$ removes immediate returns. The conditional second moment $B_b$ includes unresolved variance.

\section{The exact loss in the feedback inequality}
Set $L_a=n+a y'_a-W_a$ for a possible extension. This quantity records the loss in the upper bound $W_a\le n+a y'_a$ proved in \eqref{eq:slope}. The following identity uses the ordinary bridge law $p$ from $\xi$ to $\lambda$.
\begin{thm}[Conditional variance identity]\label{th:variance}
At every such $\xi$,
\begin{equation}\label{eq:loss}
 \boxed{\displaystyle \sum_a p_a L_a
    = \frac rN \sum_b q_b \sigma_b^2 .}
\end{equation}
\end{thm}
\begin{proof}
From \eqref{eq:master} with $y$ and $\sum p_a^0 a=0$, $\sum p_a^0 a/(a-b)=1$,
\[
 \sum_a p^0_a W_a a y'_a=\sum_b l_b(B_b-N).
\]
Equation \eqref{eq:parseval} with both functions one gives $\sum p^0_a W_a^2=N^2+\sum_b l_b y_b^2$. Subtract and use $nN-N^2=rN$.
\end{proof}

\textbf{The change of measure matters.} For $m=r+1$ let $G=n-m$ and put $H=N(1+x_r)$. Under the downward edge law, $\E_m(1/W_a)=1/H$. Therefore
\[
 \E_m W_a-H=\E_m[(W_a-H)^2/W_a].
\]
Using $y'_a=d'_a-a$ and \eqref{eq:xr}, we get the following exact feedback formula for $m<n$,
\begin{equation}\label{eq:feedback}
 \frac{G^2}{m}x_m+Nx_r
  =r+\E_m[d'_a y'_a]-\E_m L_a-\E_m[(W_a-H)^2/W_a].
\end{equation}
The term $\E_m L_a$ involves $\sum p_a W_a L_a$ at the previous shape. Equation \eqref{eq:loss} determines $\sum p_a L_a$. Replacing one by the other without accounting for the factor $W_a$ would give an unjustified improvement. For a rectangle $\sigma_b^2=0$, $Z_j=\delta\I$, and $W_a=n+a(\delta-a)$ on every allowed edge. Then $L_a=0$, while the last variance term of \eqref{eq:feedback} may still be positive.

\subsection{The sign of the loss}
For clarity, the argument for its sign is included here. Write $\eta$ for the current shape of size $m$ and $b,c$ for removable contents there. In this paragraph $W_b$ refers to the edge entering $\eta$ through $b$, and $p_a$ is the \emph{next} bridge probability at $\eta$. For a fixed $\eta$, $d_b$ is increasing in the weak sense as a function of $b$. At the endpoint this follows from $d_b=b$. For an addition $a$, conjugating $Z_{m+1}$ by $(m,m+1)$ gives the conditional value of $Z_m$ on branch $b$ as
\[
 (1-(a-b)^{-2})d_b^{\eta+a}+(a-b)^{-2}d_a^{\eta+a}.
\]
The first term is absent for a missing swapped path, when $|a-b|=1$. On the left of $a$ the weight on the larger endpoint increases with $b$. On the right the weight on the smaller endpoint decreases. The two sides are separated by $d_a^{\eta+a}$. Averaging over the common law of $a$ and inducting proves the assertion. The same argument applies to any increasing $f(Z_m)$.

On $\eta-b$ let $P_i$ project to $\eta$ when adding label $i$ from the $n-m+1$ unused labels. The normalized trace of each projection is the corresponding bridge probability into $\eta$. Applying the nonnegativity of the variance to $\sum_i P_i$, and using the squared diagonal of the adjacent transposition to compute the pair trace, gives
\[
 W_b\le l_b\left(1+\sum_a\frac{(n-m)p_a}{(a-b)^2}\right).
\]
Indeed the switched paths are killed by projection onto the prescribed intermediate type. Since $y_b=\sum_a(n-m)p_a/(a-b)$, subtraction from $n+b y_b$ using $\sum_c l_c/(a-c)=a$ gives
\begin{equation}\label{eq:slope}
 L_b\ge \sum_{c\ne b}l_c\,\frac{d_b-d_c}{b-c}\ge0 .
\end{equation}

\section{A Gaussian inequality with the shared direction retained}
Let $M$ be a unit Gram, and choose any set of selected indices $S$. For $i\in S$ use $L_i=z_i+\sqrt{1-r}\,\varepsilon_i$ with $z_i=\sqrt r\,v_i^*g$, $g$ a standard complex Gaussian, and independent standard complex private noises $\varepsilon_i$. At unselected indices take $L_j=v_j^*g$. Let $0<r<1$, $\epsilon=1-r$, $P=\E\prod|L_j|^2$, $P_{-i}$ and $P_{-ij}$ the deleted products' expectations, $a_i=1-P_{-i}/P$, $p_{ij}=P_{-ij}/P$, and $w_{ij}=|M_{ij}|^2$ for distinct selected indices. Put $g_j=|z_j|^2+\epsilon$ at selected sites and $g_j=|L_j|^2$ elsewhere, and $G_{ij}=\prod_{k\ne i,j}g_k$.

\begin{thm}\label{th:gauss}
For each $i\in S$,
\begin{equation}\label{eq:strong}
 \boxed{\displaystyle
 \frac{r a_i(1-a_i)}{r+(1-r)a_i}
 \ \ge\ r^2\sum_{j\in S\setminus\{i\}}
 w_{ij}\,p_{ij}\,\frac{\E[G_{ij}\epsilon/g_j]}{\E G_{ij}}.}
\end{equation}
Bounding the entire derivative by its squared norm alone would leave $a_i$ on the left.
\end{thm}
\begin{proof}
Use the Gaussian Hilbert norm of holomorphic polynomials in all variables. Let $f=\prod_{k\ne i}L_k$. The adjoint $D_i$ of multiplication by $L_i$ is directional differentiation, and $[D_i,L_i]=1$. Consequently $\|D_i f\|^2=P-P_{-i}=a_iP$. Conditional on $g$, project $D_i f$ onto the span of the single function $f$ in the private noises. Denote this fiberwise projection by $\Pi$. Each summand in the derivative misses one factor $L_j$. For selected $j\ne i$, resolving $1$ orthogonally to $L_j$ leaves a residual of squared norm $\epsilon/g_j$. The different residual products are orthogonal and the derivative coefficient there has squared modulus $r^2w_{ij}$. Terms missing an unselected factor lie entirely in the projected line almost surely. This proves
\[
 \|(1-\Pi)D_i f\|^2=r^2\sum_{j\in S\setminus\{i\}} w_{ij}\E[G_{ij}\epsilon/g_j].
\]

The derivative has no dependence on the private variable $\varepsilon_i$. Let $D_{z_i}$ be the adjoint of multiplication by $z_i$, so $D_{z_i}f=D_i f$. The function $\overline{z_i}f$ lies in the range of $\Pi$ in the full Gaussian $L^2$ space. Its inner product with $D_i f$ has modulus
\[
 |\langle f,z_i D_i f\rangle|=\norm{D_i f}^2=a_i P ,
\]
and its squared norm is $P-\epsilon P_{-i}=(r+\epsilon a_i)P$. Hence $\|\Pi D_i f\|^2\ge a_i^2 P/(r+\epsilon a_i)$. Subtract from $a_i P$, divide by $P$ and simplify.
\end{proof}

The correction in \eqref{eq:strong} is strict whenever $a_i>0$. It costs no nonsingularity assumption on the original Gram. This use of the Gaussian product is specific to physical Gram data. Neither the existence of the function $f$ nor the adjoint calculation follows from nonnegativity of a list of character scores.

\section{A stronger comparison at the matrix scaling step}\label{sec:matrix}

\begin{thm}\label{th:cap}
Suppose $A=V^*V$ has unit diagonal. Choose $t_i$ by minimizing $L=-\sum_i\log t_i$ over $0<t_i\le1$ subject to $V\diag(t_i)V^*\preceq T\I$, and write
\[
 H=\diag(\sqrt{t_i})A\diag(\sqrt{t_i}),\qquad
 F=H-\diag(t_i),\qquad E=\Tr F^2 .
\]
Then
\begin{equation}
 \boxed{\displaystyle \log\per A \ \ge\ L+.055\,E
        \qquad\text{for } T=26/5 .}\label{eq:055}
\end{equation}
\end{thm}
The earlier analytic draft used $.0484$ at cap $23/4$. Increasing the coefficient and lowering the cap both help the cycle estimate \eqref{eq:cycleCS}. We first establish local two-mode and reciprocal-moment estimates. The new steps are a projection onto the shared Gaussian direction, a choice of translation size separate from the cap, and a radial comparison in expectation. All decimals used as bounds denote rational numbers.

\subsection{The radial estimates}

Continue with the notation of Theorem \ref{th:gauss}. Set
\[
 V_r=1+r^2/2,\quad l_r=1/(1+r)+r/3,\quad U=A_r+B_r,
\]\[(A_r,B_r,C_r)=r^2(1-r)\big((4V_r+l_r)/3,4(V_r+l_r)/3,V_r\big).
\]
Here $A_r,B_r$ are scalar coefficients, unrelated to the Gram matrix. The local estimates give
\begin{equation}\label{eq:row}
 a_i-\frac{a_i^2}{r+(1-r)a_i}
     +\sum_j w_{ij}(A_r a_i+B_r a_j)\ \ge\ C_r\sum_j w_{ij}.
\end{equation}

\emph{Verification of the inputs.} For any unit Gram and any pair, $p_{ij}\ge1-\frac43(a_i+a_j)$. Indeed, this is $5P+3P_{-ij}\ge4(P_{-i}+P_{-j})$. Rephase the two linear forms to have real overlap $m\in[0,1]$ and write them as $\sqrt p\,u\pm\sqrt q\,v$ for $p=(1+m)/2$, $q=1-p$. The normalized sum and difference give orthogonal Gaussian modes $u,v$. When $q=0$ use an unused mode for $v$. Fix all other coordinates and write $f$ for the holomorphic product omitting the two labels. It suffices to prove
\[
 5\|(pu^2-qv^2)f\|^2-8(p\|uf\|^2+q\|vf\|^2)+3\|f\|^2\ge0.
\]
Use the orthonormal basis $u^xv^y/\sqrt{x!y!}$. The amplitude from $pu^2$ acting at $(x,y)$ meets that from $qv^2$ at $(x+2,y-2)$. Their product in modulus has factor $pq\sqrt{(x+1)(x+2)y(y-1)}$. Put
\[
 c=1/5,\qquad l=\begin{cases}0&m\le c,\\1+m&m>c,\end{cases}
 \quad \theta_x=\frac{x+1}{x+1+l},\qquad d_x=1-\theta_x .
\]
Bound twice the product by charging $q^2y(y-1)\theta_x$ to the first squared coefficient and $p^2(x+2)(x+1+l)$ to the second. The product of these charges is the square of the displayed factor. Thus the total charge at $(x,y)$ is at most $q^2 y(y-1)\theta_x+p^2x(x-1+l)$, including the boundary. Subtracting from the diagonal terms and dividing by five leaves
\[
 m^2+[2p(m+c)-lp^2]x+d_x(qy)^2-[2(m-c)+qd_x]qy .
\]
For $m\le c$ this is nonnegative term by term. Otherwise the discriminant in $qy$ is nonpositive. Indeed multiply its negative by $(x+1+l)^2$, substitute $m=(1+5t)/(5+5t)$ and clear denominators. The resulting polynomial has positive coefficients in $1,x,x^2$ and $t$ up to degree five. At $m=1$ the expression is $1+.4x$.

Under the tilt by $G_{ij}$, $|z_j|^2/r$ is a mixture of gamma random variables of shape $k+1$ and rate one. This follows by expanding squared holomorphic polynomials in one coordinate and integrating its phase. The mean of $kr$ is $(1-a_i)/p_{ij}-1$. For a variable $X$ of that shape,
\[
 \E(1-r+rX)^{-1}\ge V_r-kr l_r .
\]
For $k\ge2$ use Jensen and $1/(1+kr)\ge1-kr/(1+r)$. For $k=0,1$ test the variational formula for the reciprocal with an affine function of $X$, giving $[1+kr-r^2(k+1)/(1+(k+2)r)]^{-1}$. Direct subtraction proves the bound. Inserting these two inputs in \eqref{eq:strong} gives \eqref{eq:row}. In particular the new negative term on the left is retained.

Write $d=T-1=4.2$ and $\rho=4/5$. Recall that $r(\log P)'=\sum_{i\in S} a_i$. Indeed the selected private noises give the mean over independent decisions to keep each selected label with probability $r$, and differentiating in one retention parameter gives its deletion difference.

\begin{lem}\label{lem:price}
If the selected row sums of $w$ are at most $d$, the log permanent increases by at least $.0065\sum_{ij}w_{ij}$ from $r=\rho$ to $r=1$.
For a dilution of all sites from zero to one, suppose $w_{ij}=c_i c_j f_{ij}$, where $0<c_i\le\rho$, $f_{ij}=f_{ji}\ge0$, $f_{ii}=0$ and $\sum_j f_{ij}\le d$. Then the increase is at least $\sum_{ij}f_{ij}J(c_i,c_j)$, where
\begin{equation}\label{eq:J}
 J(t,s)=\frac{ts(23/120-.066675\,ts)}{1+.39312(t+s)}.
\end{equation}
\end{lem}

\begin{proof}
For the first assertion drop the negative correction in \eqref{eq:row} and sum. The integrand per unit weight is at least $(C_r/r)/(1+dU)$. On $[\rho,1]$ the mass of $C_r/r$ is $8963/375000$ and $U\le.63$ by substituting $r=(.8+t)/(1+t)$ in $.63-U$ and clearing denominators. This gives more than $.0065$.

For the second assertion put $Y(t)=1/(1+\tfrac12 U d\rho t)$. Multiply \eqref{eq:row} by $Y(c_i)$ and sum. The part of the resulting left side in excess of $\sum_i a_i$ is bounded above by
\begin{equation}\label{eq:lossrad}
 \sum_{i,j} \frac{f_{ij}}d Y(c_i)
  \left[k(c_i,c_j)a_i-\frac{a_i^2}{r+(1-r)a_i}\right],\qquad
 k(t,s)=dts\left(A_r+B_r\frac{Y(s)}{Y(t)}\right)-\tfrac12 U d\rho t .
\end{equation}
In fact any unused row weight can be charged the nonpositive excess $(Y(c_i)-1)a_i-Y(c_i)a_i^2/(r+(1-r)a_i)$ per unit fraction of unused weight. In both orders of $s,t$ we have $k(t,s)\le k_0=Udts/2$. Indeed, $d\rho^2(B_r-U/2)\le1$ implies $B_r d\rho s Y(s)\le1$, so
\[
 B_r d\rho s Y(s)(t-s)\le\rho-s.
\]
Substituting $Y(s)/Y(t)-1=\tfrac12 U d\rho Y(s)(t-s)$ proves the bound.

Put $D=dts$, $H=r+(1-r)a$. Then $(1-r)k_0\le .28d\rho^2/2=.37632$. For $a\ge0$ the square $(a-.559 k_0H)^2\ge0$ yields
\[
 k_0a-a^2/H\le .312481\,r k_0^2+
       [.312481(1-r)k_0-.118]k_0a\le .313\,r k_0^2.
\]
Consequently \eqref{eq:lossrad} costs at most $.313\,r U^2D^2/4$ inside its brackets. After division by $r$ the directed price is at least
\[
 ts\int_0^1 \frac{C_r/r-.313\,D U^2/4}{1+Ud\rho t/2}\dd r .
\]
The numerator is nonnegative and has mass at least $23/120-.0635D/4$. Under this weight the mean of $U$ is at most $.468$. Indeed $\int (U-.468)C_r/r\le0$ and
\[
 \int U^2(U-.468)\ \ge\ .468\int U(U-.468)\ \ge 0,
\]
where the first difference is $\int U(U-.468)^2$. Jensen's inequality bounds the average reciprocal below by $1/(1+.78624t)$. Apply it again to the two directions $t,s$ to get \eqref{eq:J}.

For reproducibility the scalar checks above are
\[
 (1-r)U\le .28,\quad B_r-U/2\le1/(d\rho^2),\quad U^2\le(5/2) C_r/r .
\]
Substitute $r=t/(1+t)$, $t\ge0$, in the last two differences after moving the smaller term to the right. All numerator coefficients are nonnegative. For the first use the two substitutions $r=t/(2+2t)$ and $r=(1+2t)/(2+2t)$. The integrals on $[0,1]$ are
\begin{align*}
 \int C_r/r&=23/120,\\
 \int U C_r/r&=31847/4536-10\log2<.0895,\\
 \int U&=-347/180+(10/3)\log2<.383,\\
 .202<\int U^2&=7720939/1122660-(260/27)\log2<.2027 .
\end{align*}
Here $.313\cdot.2027<.0635$.
\end{proof}

\subsection{One trial distribution for all labels}

The idea of translating the Gaussian and averaging a logarithm was motivated by Lemma 3.1 in Teng Zhang's \href{https://arxiv.org/pdf/2612.07595}{\emph{A solution to Chollet's permanent conjecture}}. Here a single change of probability handles the whole product. The point of the change is that each marginal keeps a nonnegative expansion in occupation numbers.

Let $X$ be exponential of mean one. Define, in this subsection,
\[
 L_k(t)=\frac{\E X^k\log(t+X)}{k!},\qquad
 D_k(t)=L_{k+1}(t)-L_k(t),\qquad A(t)=\E\frac{1}{t+X}.
\]
For $t\ge0$ integration by parts gives
\begin{equation}\label{eq:kernel}
 D_k(t)=\frac1{(k+1)!}\E\frac{X^{k+1}}{t+X}
 =\int_0^1(1-u)^k\exp\left(-\frac{tu}{1-u}\right)\dd u .
\end{equation}
For the second equality use the Laplace integral of the reciprocal and set $u=v/(1+v)$. At positive $t$ we have $L_0(t)=\log t+A(t)$ and $D_0(t)=1-tA(t)$. At zero these are $-\gamma$ and $1$.

\begin{lem}\label{lem:trial}
Let $g$ be standard complex Gaussian and $h$ an independent centered circular complex Gaussian with covariance $B\succeq0$. For each unit $v_i$ put $s_i=|v_i^*g|^2$ and $z_i=v_i^*Bv_i$. Use $x_i>0$, $0\le y_i\le x_i$ and write
\[
 P_y=\E\prod_i\frac{y_i+s_i}{1+y_i},\qquad
 p_i=\frac1{1+z_i},\qquad b_i=p_i y_i .
\]
Suppose $D_0(x_i)\le p_iD_0(b_i)$ for every $i$. Then
\begin{align}
 \log P_y&\ge \log P_x-\Tr B+\sum_i R(y_i,z_i,x_i),\label{eq:onetrial}\\
 R(y,z,x)&=\log\frac{(1+x)(1+z)}{1+y}
 + L_0(b)-L_0(x)+\frac{pD_0(b)-D_0(x)}{1+x},\qquad b=py. \notag
\end{align}
\end{lem}
\begin{proof}
Use the probability density $\prod_i(x_i+s_i)/(1+x_i)$ divided by $P_x$ relative to the law of $g$, leaving $h$ independent. In $P_y$ translate $g$ to $g+h$ for each fixed $h$. The logarithm of the Gaussian density ratio is $-2\Re\langle g,h\rangle-\|h\|^2$, with mean $-\Tr B$ under the trial law. Jensen's inequality now reduces the assertion to bounding each expected log ratio
\[
 \log\frac{(1+x_i)(y_i+|v_i^*(g+h)|^2)}{(1+y_i)(x_i+s_i)}
\]
below by $R(y_i,z_i,x_i)$. All the logarithms are integrable under polynomial weights. This follows from the one-dimensional Gaussian marginals and Cauchy--Schwarz, including $y_i=0$.

Fix $i$, suppress subscripts, and first omit the label's own factor $x+s$. In the coordinate $G=v_i^*g$ the phase average of the other factors is a nonnegative linear combination of $|G|^{2k}$. Indeed expand a product of sums of squared moduli, then expand each holomorphic polynomial in $G$ and integrate its phase. The conditional expectation of the log ratio over $h$ is radial in $G$. It suffices to treat each $k$ separately.

Write $v_i^*h=\sqrt z\,H$ with $H$ standard and independent, using a fresh $H$ at $z=0$. Rotate $G,H$ to $U=\sqrt p\,G+\sqrt{1-p}\,H$ and its orthogonal partner $V$. Under the tilt $|G|^{2k}/k!$, the radial distribution of $U$ is a mixture of the laws with weights $|U|^{2j}/j!$, where $j\sim\mathrm{Bin}(k,p)$. This follows by expanding $G^k$ in $U,V$ and using $\E|V|^{2l}=l!$. Thus the part of the mean after removing the constant logarithm in $R$ is
\[
 F_k=\E_{j\sim\mathrm{Bin}(k,p)}L_j(b)-L_k(x).
\]
By adding one Bernoulli trial and using \eqref{eq:kernel},
\[
 F_{k+1}-F_k
 =\int_0^p(1-u)^k e^{-bu/(p-u)}\dd u
  -\int_0^1(1-u)^k e^{-xu/(1-u)}\dd u .
\]
The first density minus the second, extended by zero for the first term above $p$, changes sign at most once, from positive to negative. On $0<u<p$ its sign is that of $px-b-(x-b)u$. The mass difference is $pD_0(b)-D_0(x)\ge0$. Multiplying by the decreasing function $(1-u)^k$ preserves this inequality, as seen by subtracting its value at the crossing. Hence $F_k$ increases with $k$ in the weak sense.

Restoring $x+s$ replaces $F_k$ by $[xF_k+(k+1)F_{k+1}]/(x+k+1)$. Its minimum occurs at $k=0$ because both entries and the weight of the larger entry increase. At zero the result is exactly the nonconstant part of $R$.
\end{proof}

\subsection{Choosing the trial and paying for the scaling}

\begin{proof}[Proof of Theorem \ref{th:cap}]
We can obtain the scaling and its multiplier together. For $s\ge0$ set $\varphi(s)=s$ up to $s=1$ and $\varphi(s)=1+\log s$ thereafter. Maximize
\[
 \sum_i\varphi(v_i^*Wv_i)-T\Tr W\qquad (W\succeq0).
\]
A maximum exists since $v_i^*Wv_i\le\Tr W$ and the trace term dominates the logarithmic growth. Write $s_i=v_i^*Wv_i$ at the maximum, and take $t_i=\varphi'(s_i)=1/\max(1,s_i)$. The right derivative in direction $xx^*$ gives $\sum_i t_i |v_i^*x|^2\le T\|x\|^2$. Varying $W$ by a scalar factor near one gives
\[
 T\Tr W=\sum_i t_i s_i,\qquad t_i s_i\le1,\quad t_i s_i=1\ \text{if }t_i<1.
\]
These $t_i$ minimize $L$. In fact for any feasible $u$,
\[
 \sum_i\log(u_i/t_i)\le\sum_i (u_i-t_i)/t_i
 \le\sum_i(u_i-t_i)s_i\le 0,
\]
using $u_i\le1$ at the unsaturated sites $s_i<1$ and the cap tested against $W$ for the last inequality. Equality requires $u=t$.

Also $H^2\preceq TH$. Thus
\[
 e_i=\sum_{j\ne i}|F_{ij}|^2\le t_i(T-t_i)\le d .
\]
Use $B=(15/4)W$ and $z_i=v_i^*Bv_i$. Then $t_i z_i\le15/4$ with equality if $t_i<1$. Select $S=\{i:z_i\le16/9\}$, on which $t_i=1$. Suppress the index and define
\[
 (y,x)=\begin{cases}
 (1/4,\,1/4+z)&i\in S,\\
 (0,\,z-3/8)&i\notin S,
 \end{cases}
 \quad q=\frac1{1+x},\qquad c=q/t,\qquad
 G=R(y,z,x)-tz/T+\log t .
\]
Directly $.2285\le c\le.8$, and $c\ge.33$ on $S$. Put
\[
 P(c)=.014(.8-c)+.15(.8-c)^2,\qquad
 O(c)=\max\left\{.039,\ .065+\frac{.065-.039}{.416-.2285}(.2285-c)\right\}.
\]
Write $a_i=P(c_i)$ on $S$ and $a_i=O(c_i)$ elsewhere. We will verify
\begin{equation}\label{eq:twotests}
 D_0(x)\le pD_0(b),\qquad G\ge t(T-t)a_i,\qquad p=(1+z)^{-1},\quad b=py.
\end{equation}

First see why this suffices. Diluting the selected labels to $\rho$ gives $P_y$ by integrating the private noises. By Wick expansion $P_x$ is a unit Gram permanent with off-diagonal entries $\sqrt{c_i c_j}F_{ij}$. Since $\Tr B=\sum_i t_i z_i/T$, Lemmas \ref{lem:price} and \ref{lem:trial} give
\begin{equation}\label{eq:finalpair}
 \log\per A-L\ge\sum_{i\ne j}|F_{ij}|^2
 \left[\frac{a_i+a_j}2+J(c_i,c_j)+.0065\,\mathbf 1_{\{i,j\in S\}}\right].
\end{equation}
Indeed $\sum_i G_i\ge\sum_i e_i a_i$. We show that the bracket is at least $.055$.

For two selected labels set $s=c_i,t=c_j,m=(s+t)/2$. The sum of the first two terms is at least $P(m)+J(m,m)$, since the difference times $1+.78624m$ equals
\[
 (m^2-st)[.15(1+.78624m)-23/120+.066675(st+m^2)]\ge0
\]
by $s,t\ge.33$. For an outside label it suffices to take $(s,a)=(.2285,.065)$ or $(.416,.039)$. In fact set
\[
 C(s,a,t,d',b')=\left(\frac{a+d'}2-b'\right)(1+.39312(s+t))
      +st(23/120-.066675st).
\]
For fixed $t,d'\ge0$, $C(s,O(s),t,d',.055)$ is concave between the indicated endpoints. On $[.416,.8]$ it increases for $.2285\le t\le.8$, by differentiation. Two outside endpoints in any combination give $C>0$. The remaining three tests on $.33\le t\le.8$ are
\[
\begin{array}{c|c}
\text{expression required to be nonnegative}&\text{split point}\\\hline
 C(t,P(t),t,P(t),.0485)&.525\\
 C(.2285,.065,t,P(t),.055)&.70\\
 C(.416,.039,t,P(t),.055)&.59
\end{array}
\]
On either subinterval $[l,r]$, substitute $t=(l+rv)/(1+v)$ and clear denominators. All numerator coefficients are positive. This proves the claim about the bracket.

\lead{Checking the scalar tests.} Write $U$ for the rational upper bound on $\log$ in \eqref{eq:lograt}, and $\underline U(x)=-U(1/x)$. In the selected case write $Y=1/4$, $e=A(Y)$ and
\[
 H_w(u)=\E\frac{w(X)}{(X+Y)(X+u)},\qquad
 A(u)=e+(Y-u)H_1(u),\quad uA(u)=Ye+(u-Y)H_X(u).
\]
For $u>0$ use the lower bounds
\[
 H_1(u)\ge D(u)=\frac{1.66+2.51u}{.20224+2.169u+1.875u^2},\qquad
 H_X(u)\ge B_0(u)=\frac{.12459+.13408u}{.11151+.44108u+.20224u^2}.
\]
To verify them put $f=4-e$, $j=(16-f)/2$. Integration by parts gives the first three inverse moments of $X+Y$ as $e,f,j$. The corresponding moments $a,b',c'$ under weight $X$ are $1-Ye,e-Yf,f-Yj$. Apply $1/r\ge2h-rh^2$ to $r=X+u$ under weight $w(X)/(X+Y)$, optimizing over $h=\alpha+\beta/(X+Y)$. With $d'=u-Y$ this yields
\[
 H_w(u)\ \ge\
 \frac{a^2(b'+d'c')-2ab'(a+d'b')+(b')^2(1+d'a)}
 {(1+d'a)(b'+d'c')-(a+d'b')^2}.
\]
The denominator is a positive Gram determinant. Inserting $1.3408\le e\le1.341$ gives the two stated fractions by rounding numerator coefficients down and denominator coefficients up. The bounds follow by substituting $e=(1.3408+1.341v)/(1+v)$ in each coefficient difference and clearing denominators.

For completeness the estimate on $e$ follows from
\[
 \exp(-Y) A(Y)=-\gamma-\log Y+\int_0^Y\frac{1-e^{-u}}u\dd u ,
\]
obtained by splitting the integral of $e^{-u}\log u$ at $Y$ and integrating by parts. Use $.57719\le\gamma\le.57722$. Indeed $H_n-\log n-1/(2n)+1/[12n(n+a)]$ bounds $\gamma$ above at $a=0$ and below at $a=1$, where $H_n=\sum_{j=1}^n1/j$. The successive differences have signs $-,+$ respectively by using $\underline U,U$ for $\log(1+1/n)$ and expanding at $n=1+v$. Both sequences tend to $\gamma$. Take $n=16$. The integrand differs from $1-u/2+u^2/6-u^3/24$ by at most $u^4/100$. In these and subsequent constant evaluations one may bound logarithms by reducing to $[1,2]$ and summing the first sixteen odd powers in $2\operatorname{arctanh}((x-1)/(x+1))$ with a geometric tail.

For $0\le z\le16/9$ define $m=1.3408+(Y-b)D(b)$. The two differences in \eqref{eq:twotests} are bounded below respectively by
\begin{align*}
 &p[1-1.3408Y+(Y-b)B_0(b)]-1+1.3408Y+zB_0(x),\\
 &m+q[p(1-bm)-1-1.3408+zD(x)]-U(5xq)-z/T-dP(q).
\end{align*}
The second replacement uses $1-qbp-q\ge0$. Substituting $z=16v/[9(1+v)]$ in each expression and clearing denominators gives nonnegative coefficients.

For $z\ge16/9$ we use
\[
 \frac{x+3}{x^2+4x+2}\le A(x)\le\frac{x+1}{x(x+2)} .
\]
Test the same reciprocal inequality with $h=(x+4-X)/(x^2+4x+2)$ for the lower bound. For the upper bound use $h=1/(x+2)$ on $\E[X/(x+X)]$. The first test in \eqref{eq:twotests} now follows from $x\ge6/5$. For the second,
\[
 G\ge \underline U\!\left(\frac{t(1+z)(1+x)}{x}\right)-.5773+
 pq-q\left(1+\frac{1+x}{x(x+2)}\right)-tz/T .
\]
At $t=1$ subtract $d$ times each affine branch of $O(q)$ and put $z=(16/9+(15/4)v)/(1+v)$. For $tz=15/4$ subtract $.065t(T-t)$ and put $z=15/4+v$, $t=15/(15+4v)$. In all three cases the numerator has positive coefficients after clearing positive denominators. Endpoints follow by continuity. This proves \eqref{eq:twotests} and completes the proof of \eqref{eq:055}.
\end{proof}

For the other side of the comparison, $D_\lambda(A)\le e^L D_\lambda(\I+F)$ follows from tensor monotonicity in Appendix \ref{app:short} and $H\preceq\I+F$. Sections \ref{sec:cycles}--\ref{sec:tail} estimate this character score at the same cap.

\section{Using the exterior boxes in the feedback inequality}\label{sec:exterior}
The negative correction in the earlier inequality (G8) comes from the area already observed outside the square. We keep that area in the estimate. It pays for unusually large rates of further additions on the protruding edge, even for a single observed shape.

\begin{thm}\label{th:edge}
Suppose $(h^h)\subseteq\lambda\subseteq(w^h)$ with $h\le w\le11h/4$. Put
\[
 j=n-h^2,\qquad \Delta=w-h,\qquad
 H=\max\{(h+w)^2/4,\ 2h\Delta+\Delta^2/8\},\qquad K=H-h^2 .
\]
Then for $1\le m<n$,
\begin{equation}\label{eq:G8}
 (n-m)^2 x_m+m(n-m+1)x_{m-1}
       \le m(m-1+j)+j(K-j).
\end{equation}
In particular the second candidate for $H$ in the manuscript, $(h+w)\Delta$, can be reduced by $7\Delta^2/8$. The first candidate is unchanged.
\end{thm}

\begin{proof}
Fix an observed shape $\eta$ of size $m$. Write $W_a=(n-m)p_a/p^0_a$ for its forward rates. At size $m$, \eqref{eq:master} for the constant observable gives
$W_a=(n-m)+\sum_b l_b y_b/(a-b)$. Hence
\[
 \sum_a p^0_a W_a^2=(n-m)^2+m\overline{y^2},
 \qquad
 \sum_a p^0_a W_a a^2=m(n-m)+m\overline{b y}.
\]
For the second equality use the first two moments $0,m$ of the Plancherel increment and $\sum_a p_a^0 a^2/(a-b)=b$. Thus
\begin{equation}\label{eq:fermi}
 m\,\overline{d y}=\sum_a p^0_a W_a(W_a+a^2-n).
\end{equation}

Let $P=(h^h)$, $V=P\cup\eta$, $r=|V|-h^2$. Write $W^0$ for the rates with terminal shape $V$, zero if $V=\eta$. We need
\[
 0\le W^0_a\le W_a\le(h+a)(w-a),\qquad
 \sum_a p^0_a(W_a-W^0_a)=j-r,\qquad W_a^0\le h^2-a^2\quad(|a|\le h).
\]

\lead{Monotonicity under growth.} Write $g(X,Y)=f^{Y/X}/(|Y|-|X|)!$ for $X\subseteq Y$ and zero otherwise. On pairs of diagrams this function is log-supermodular,
\[
 g(X,Y)g(X',Y')\le g(X\cap X',Y\cap Y')g(X\cup X',Y\cup Y').
\]
Here is a counting proof. The number $k_d(X,Y)$ of weak chains $X=X_0\subseteq\cdots\subseteq X_d=Y$ has this property at $d=0$. It persists under $k_{d+1}(X,Y)=\sum_{X\subseteq Z\subseteq Y}k_d(X,Z)$ by the four functions inequality. Indeed take the two summands and the corresponding summands for the intersection and union pairs, extending by zero off the summation intervals. Induction gives $f(S)g(T)\le p(S\cap T)q(S\cup T)$ for these four functions. All diagrams involved lie in $Y\cup Y'$, and we can extend by zero to arbitrary subsets. Summing out one binary coordinate preserves this inequality. The diagonal terms obey the required bounds, while the two mixed terms $s=f_0 g_1,t=f_1 g_0$ satisfy $s,t\le c=p_0q_1$ and $st\le c\,p_1q_0$ by the diagonal bounds. Hence $s+t\le c+p_1q_0$ by $(c-s)(c-t)\ge0$, also when $c=0$. Eliminating all coordinates proves the sum inequality.

For $l=|Y|-|X|$ divide $k_d(X,Y)$ by $d^l$. The limit is $g(X,Y)$ because a chain with $i$ strict steps contributes a factor $\binom di$ for their positions, and the $l$-step strict chains are exactly the standard fillings. The powers of $d$ agree on the two sides by inclusion--exclusion. This proves the stated property.

For $X=\eta$ and $Y=\eta+a$ we have
\[
 p^0_a(\eta)=\frac{g(\varnothing,Y)}{g(\varnothing,X)},\qquad
 p^0_a(\eta)W_a=\frac{g(Y,\lambda)}{g(X,\lambda)}.
\]
The second ratio increases weakly when $\lambda$ grows. The first increases weakly when we enlarge $\eta$ while keeping the added box outside and addable, by applying the same inequality to the two upper endpoints. The upper rate follows by enlarging to $(w^h)$ and using the scalar field formula of Section 3. It holds also on impossible edges since $-h\le a\le w$. The mean difference follows from the sizes of $\lambda,V$. For an addition inside $P$, the baseline skew reduces to $P/(\eta\cap P)$, with exactly the same remaining boxes before and after the addition. Thus $W_a^0=(h^2-a^2)p_a^0(\eta\cap P)/p_a^0(\eta)\le h^2-a^2$. Outside $P$ the baseline vanishes.

\lead{Paying for the exterior.} For $|a|\le h$ we now have
\[
 W_a(W_a+a^2-h^2)\le H(W_a-W_a^0).
\]
For $a>h$ the excess over this bound is at most $W_a((h+a)\Delta-H)_+$. This same box is addable to $V$ and $p_a^0(\eta)\le p_a^0(V)$.

To bound the total, use a Plancherel step $A$ from $V$. Its bottom removable content is $c=V_h-h\ge0$. Every addable content is either $-h$ or strictly greater than $c$. Thus $1/A\le1/(A-c)$, whose expectation is zero by Section 2. The first two moments give
\begin{equation}\label{eq:strip}
 0\le \E\frac{(A+h)(A-h)^2}{A}
 =\E\left(A^2-hA-h^2+\frac{h^3}{A}\right)
 \le |V|-h^2=r.
\end{equation}
This single law retains the correction without a separate hook product.

For $0\le b\le\Delta$ we claim
\begin{equation}\label{eq:pay}
 (h+b)(\Delta-b)\big((2h+b)\Delta-H\big)_+\le H b^2 .
\end{equation}
For the nontrivial case put $t=\Delta/h>0$, $v=b/\Delta$. Using $H\ge2h\Delta+\Delta^2/8$ and collecting terms reduces it to
\[
 3v^2-\tfrac98 v+\tfrac18+
      t(v^3-v^2+v/8)\ge0,\qquad 0\le v\le1,\quad 0\le t\le7/4.
\]
At $t=0$ the discriminant is negative. At $t=7/4$, substituting $u=v-1/4$ gives
$7u^3/4+41u^2/16+3u/64+1/256>0$, since $u\ge-1/4$. Linearity proves the claim.

Multiplying \eqref{eq:pay} by $(2h+b)/(h+b)$ with $b=a-h$ and using the rectangular upper rate, the excess weighted by $p_a^0(\eta)$ is at most
\[
 H p_a^0(V)\frac{(a+h)(a-h)^2}{a}.
\]
Distinct expensive additions remain distinct at $V$. By \eqref{eq:strip} their total costs at most $Hr$, exactly the reserve in $H(j-r)$. Consequently
\[
 \sum_a p_a^0 W_a(W_a+a^2-h^2)\le H j .
\]
Subtract $j(n-m)$ in \eqref{eq:fermi}, average over $\eta$, and use \eqref{eq:feedback} and \eqref{eq:slope} to obtain \eqref{eq:G8}.
\end{proof}

\section{Moment bounds for a marked label}
Assume $\lambda$ has height $h$, width $w$, and contains $(h^h)$. Put $C=w-1$. In the notation of Section 2, $Z_j$ takes values between zero and $C$. Thus $\sigma_b^2\le C^2/4$. Also $Y_j$ is the last Jucys--Murphy element on $\{j,r+1,\ldots,n\}$ and has norm at most $C$, by restriction. Hence
\[
 0\le B_b\le C^2,\qquad 0\le B_b-y_b^2\le C^2/4.
\]
\begin{lem}\label{lem:unseen}
For $0\le r<n$, $N=n-r$, the conditional mean among the unused labels satisfies
\[
 |F_y|\le \frac{n\delta+r(h-r/h)}N .
\]
At $r=0$ use $F_y=\delta$.
\end{lem}
\begin{proof}
The quantity $F_y$ from \eqref{eq:second} is the normalized conditional trace of the sum of the $N-1$ exchanges from one unused label to the others. Its absolute value is bounded by the maximum of $|2\sum_{e\in\nu}c(e)|/N$ over subdiagrams $\nu\subseteq\lambda$ of size $N$, by restriction. The following direct comparison works for every such subdiagram.

Write $S(\alpha)=2\sum_{e\in\alpha} c(e)$, pad $\nu$ to $h$ rows, and let $r_i=\lambda_i-\nu_i$, so $\sum r_i=r$. For $i<j$ put $d=r_j-r_i$. Then
\[
 d(h-d)\le r_i\nu_i+r_j\nu_j .
\]
For $d\le0$ this is immediate. For $d>0$ we have $d\le\nu_i$ since $\lambda_i\ge\lambda_j$, $d\le r_j$, and $h-d\le\nu_j+r_i$ since $\lambda_j\ge h$. Multiplying gives the inequality.

Using $S(\alpha)=\sum_i\alpha_i(\alpha_i+1-2i)$ we obtain
\begin{align*}
 h\big(S(\lambda)-S(\nu)+hr\big)-r^2
 &=2h\sum_i r_i\nu_i-\sum_{i<j}(r_j-r_i)(h-r_j+r_i)\\
 &\ge (h+1)\sum_i r_i\nu_i\ge0.
\end{align*}
Thus $S(\nu)\le n\delta+r(h-r/h)$. For the lower bound, any diagram $\alpha$ of size $l$ in at most $h$ rows satisfies $S(\alpha)\ge l(l/h-h)$ by the sum of squares of row lengths and $\sum_{i<j}(\alpha_i-\alpha_j)\ge0$. Applying this to $\nu$ and $\lambda$ gives $-S(\nu)\le N(h-N/h)$ and $\delta\ge n/h-h$. Finally $n\delta+r(h-r/h)-N(h-N/h)\ge2N(n/h-h)\ge0$. This proves the bound.
\end{proof}

\section{Paying for a long first row}\label{sec:width}

There is a useful tradeoff between two measurements on the \emph{same} tensor. A tall old column makes one contraction expensive. It also lowers a shift in the other measurement and increases its contribution to the comparison. We keep the old symmetry type fixed until we have used both effects.

\begin{prop}\label{prop:width}
A violation of least height $h$ must have $h\ge13$. Through height 24 its width is at most the number indicated below.
\[
\begin{array}{c|rrrrrrrrrrrr}
 h&13&14&15&16&17&18&19&20&21&22&23&24\\\hline
 w_{\max}&16&20&24&28&32&36&38&40&42&46&50&54
\end{array}
\]
\end{prop}

\begin{proof}
A single row gives the permanent. Appendix \ref{app:short} forces the width $b$ to be at least the height. In proving the first-row test \eqref{eq:rowtest} of Appendix \ref{app:row} we may raise the reference height, since the coefficients $a_l$ decrease and the moments $B_l$ are nonnegative. For heights up to twelve use the reference $\min(12,b)$. In this section $h$ denotes the reference value. Write
\[
      k=h-2,\qquad a_l=\binom bl\Big/\binom{k+l}l .
\]
On a fixed active old type $\kappa$, Appendix \ref{app:row} represents the required difference as the mean of $A-(-1)^jD$ over mixed spectral rows. A row with $j$ shifts $u_i$ has
\[
 A=\sum_l a_l m_l,\qquad D=\prod_{i=1}^j(u_i-1)/\fall bj,\qquad
 \sum_l\fall bl m_l\fall z{b-l}=\fall z{b-j}\prod_{i=1}^j(z+u_i).
\]
The $m_l$ are nonnegative, vanish for $l>j$ and have expectations $B_l$. The $u_i$ are distinct integers in $[b+2-h,2b-1]$. Evaluation at $z=b+k,b-j$ respectively and comparison with the largest shifts give
\[
 \frac A D\ge R_j=\frac{\binom{h+3b-3}j\binom bj}
 {\binom{2b-2}j\binom{h+j-2}j},\qquad
 \frac{m_j}D\ge V_j=\frac{\binom{3b-j-1}j}{\binom{2b-2}j}.
\]
Here $R_j$ is local to the first-row analysis, distinct from the restriction sum in \eqref{eq:V}. The ratios
\begin{equation}\label{eq:tailratio}
 \frac{R_{j+1}}{R_j}=\frac{h+3b-3-j}{h-1+j}\frac{b-j}{2b-2-j}
\end{equation}
decrease weakly in $j$, factor by factor, and also in $h$. Thus $R_j$ is log concave, including for real reference heights $h\ge 2$.

\lead{Moving weight between moments.} Take $q$ to be the largest even integer at most $b$, and put $d=b-q$. If $R_q\ge1$, we are done by $R_0=1$ and log concavity. Otherwise, for $1\le l<q$ put $s_l=\lfloor(b-l-1)/2\rfloor$, $x_i=(\kappa'_i-1)_+$. We have
\[
 B_q\le\binom bq K_l B_l,\qquad
 K_l=\prod_{i=1}^{q-l} F_i(x_i)\le K_l^*=
 \prod_{v=l+1}^{q}\frac{1+k/v}{1+k/(v+s_l)}
\]
by \eqref{eq:contraction}, with $F_i$ there using $\sigma=s_l$. Choose distinct lower indices $\mathcal L\subseteq[1,q-1]$ and $0<t<1$. Subtract $M=t\sum_{l\in\mathcal L}a_l m_l$ and add $t\,m_q\sum_{l\in\mathcal L}a_l/(\binom bq K_l)$. This cannot increase the expectation. We have $A-M\ge(1-t)A$. Odd rows are safe, and the empty row loses nothing. By log concavity it suffices to check
\begin{align}
 (1-t)\min(R_2,R_{q-2})&\ge1,\label{eq:subtop}\\
 \frac{A-M}D+\frac{tV_q}{\binom bq}\sum_{l\in\mathcal L}\frac{a_l}{K_l}
 &\ge1\quad\text{on every row with $j=q$}.\label{eq:marks}
\end{align}
We use a correction only for $b\ge8$.

\lead{Propagating the estimates.} Taking $h=b$ in $R_2$ gives $2(4b-3)/(2b-3)>4$. For $b\ge2h$ take $h=b/2$ as a lower test to obtain $R_2\ge (7b-6)(7b-8)/(2(2b-3)(b-2))>10$.
For $b\ge10$ and $2h\le b+14$, each of $R_{b-1},R_{b-2},R_{b-3}$ increases with $b$ at fixed $h$. Indeed the ratio for $R_{b-1}$ under a unit increase of width is
\[
 \frac{(b+1)(3b+h)(3b+h-1)(3b+h-2)}
 {2(2b-1)(2b+h)(2b+h-1)(b+h-2)} .
\]
This decreases with $h$ by pairing factors. At $h=(b+14)/2$ the numerator minus denominator is
$(43y^4+1417y^3+15534y^2)/8+7393y+3760$ with $y=b-10$. Now use the increasing ratios
\[
 \frac{R_{b-2}}{R_{b-1}}=\frac b{h+2b-1}\frac{b+h-3}2,\qquad
 \frac{R_{b-3}}{R_{b-2}}=\frac{b+1}{h+2b}\frac{b+h-4}3 .
\]

To propagate \eqref{eq:marks} at fixed parity, keep the distances $m=b-l$ fixed. At fixed $d$ the product $K_l^*$ decreases, since $q-l$ and $s_l$ stay fixed and every $v$ increases. Under $(b,l)\mapsto(b+1,l+1)$ the multiplier of $a_l$ is $(b+1)/(k+l+1)$. For $d=0$ use $V_b=(2b-1)/(b-1)>2$ and $m\ge k$. For $d=1$ use increasing $V_{b-1}=2(2b-1)/(b+1)$ and $m\ge k+1$, so even $a_l/b$ increases. Apply two unit shifts for one step of fixed parity.

\lead{The uncorrected and uniform cases.} At widths $2,3,4,5,6,7,9$ with $h=b$, the bounds $R_q\ge 10,6,3.17,4.85,1.23,2.90,1.50$ follow immediately. At heights $12$ through $17$, start odd widths at $19,23,27,31,35,39$ respectively. There $R_{b-1}>1.09$ in each case, so all subsequent odd widths at that height need no correction.

For even widths the table gives distances $m$ and lower bounds for $R_{b-2}$ and $U=2\sum a_l/K_l^*$ at the specified $b$. A star denotes a single width. Otherwise apply propagation from there. Use $t=2/3$ through height 12, $3/5$ at heights 13--16 and $1/3$ thereafter. Thus $(1-t)R_{b-2}\ge1$ and $tU\ge1$.
\[
\begin{array}{c|rcrr@{\quad}c|rcrr}
 h&b&m&R_{b-2}&U&h&b&m&R_{b-2}&U\\\hline
 8&8^*&4\text{--}6&4.79&1.86&17&34&20&4.14&3.39\\
 10&10^*&4\text{--}9&3.08&1.55&18&38&23&4.61&5.70\\
 12&16^*&9\text{--}12&3.23&1.58&19&40&24&3.19&5.89\\
 12&18&10\text{--}12&4.78&2.10&20&42&25&2.20&4.99\\
 13&18^*&8\text{--}13&2.60&1.82&21&44&26&1.50&5.11\\
 13&20&11\text{--}14&3.79&2.45&22&48&29&1.59&8.62\\
 14&22&13\text{--}16&2.93&2.17&23&52&32&1.69&17.17\\
 15&26&16,17&3.30&2.01&24&56&35&1.79&27.61\\
 16&30&18&3.70&1.91&&&&&
\end{array}
\]
For odd widths at heights 18--24 use $t=.89$ and $l=h-7,\ldots,h+1$. The table uses $U=(V_q/b)\sum a_l/K_l^*$, and gives lower bounds at the first odd width. Here $b\ge2h$.
\[
\begin{array}{c|rrrrrrr}
 h&18&19&20&21&22&23&24\\
 b&37&39&41&43&47&51&55\\\hline
 R_{b-3}&25.70&18.92&13.80&9.97&11.46&13.08&14.84\\
 U&1.570&1.404&1.267&1.129&1.990&3.450&6.015
\end{array}
\]
All entries can be checked by multiplying short rational products. For example, with $s=s_l$ the uniform summand simplifies by cancellation to
\[
 \frac{a_l}{K_l^*}
  =\frac{\binom bl}{\binom{k+q}k}
     \frac{\binom{q+s+k}k}{\binom{l+s+k}k}.
\]
This also gives a way to check the tables using just Pascal's rule.

\lead{Two supporting lines.} The remaining widths use $l=1,\ldots,L$. Let $T_i=b+i-2$, $P_i=h+2b+i-3$, $v_i=q-i+1$. Each mark has its own interval $I_l=[d+1,q-l]$ and its own mean $X_l$ of the $x_i$ there. Put
\[
 \begin{aligned}
 Y_l(y)&=R_q\prod_{i\in I_l}\frac{1-y/P_i}{1-y/T_i},&
 G_l(y)&=\sum_{i\in I_l}\left(\frac1{T_i-y}-\frac1{P_i-y}\right),\\
 U_l(y)&=\frac{tV_q a_l}{\binom bq\prod_{i=1}^d F_i(k)
                          \prod_{i\in I_l}F_i(y)},&
 J_l(y)&=\sum_{i\in I_l}\left(\frac1{v_i+y}-\frac1{v_i+s_l+y}\right).
 \end{aligned}
\]
By \eqref{eq:profile1}--\eqref{eq:profile2} at $X_l$, and then convexity of the two products (their logarithms are convex), for any $0\le y\le k$ the following hold on row $q$,
\begin{align}
 A/D &\ge Y_l(y)\big[1+G_l(y)(X_l-y)\big],\label{eq:posline}\\
 \frac{tV_q a_l}{\binom bq K_l}
     &\ge U_l(y)\big[1-J_l(y)(X_l-y)\big].\label{eq:negline}
\end{align}
The opposite slopes in these formulas are why it helps to condition on the active type. Below, an omitted argument means evaluation at the indicated $y$.

\lead{Two even widths.} Use $h=12$, $L=6$, $t=.43$, and $y=4.1,5$ for $b=12,14$ respectively. Both have $R_{b-2}>1.76$. For mark $l$ use a fraction $p_l=U_lJ_l/(Y_lG_l)$ of $A/D$. Multiplying \eqref{eq:posline} by $p_l$ and adding \eqref{eq:negline} cancels $X_l-y$ exactly. The rational products give
\[
\begin{array}{c|cc}
 b&\sum p_l\ \text{at most}&\sum(p_lY_l+U_l)\ \text{at least}\\\hline
 12&.521&1.083\\
 14&.455&1.285
\end{array}
\]
Since $1-t=.57$, the available part of $A/D$ covers all fractions. This proves \eqref{eq:marks}.

\lead{The retained polynomial for the odd widths.} Here $q=b-1$ and $t=3/4$. We need more than the fraction $1-t$ of the reference. Index the increasing shifts by $i=2,\ldots,b$, and put
\[
 r_i=\frac1{u_i-1}\ge\frac1{T_i-x_i},\qquad
 \rho_i=T_i r_i-1\ge x_i/T_i,\qquad g_i=\frac1{T_i}-\frac1{P_i}.
\]
The shift inequality is the ordered-column observation in Appendix \ref{app:profile}. After division by $D$ the Newton polynomial is
\[
 \fall bq z\prod_{i=2}^b \big[(1+C_i)+\rho_i C_i\big],
 \qquad C_i=(z+1)/T_i .
\]
Regard $A/D,M/D$ and their difference as linear functionals of this polynomial. All three are nonnegative on nonnegative sums of falling factorials, since each retained weight is nonnegative. Multiplication by $z+1$ preserves this cone by $(z+1)\fall zj=\fall z{j+1}+(j+1)\fall zj$. Hence every term in the expansion in $\rho$ belongs to the cone. We may keep just the constant and the terms of degree one.

In the constant polynomial in $\rho$ the two functional values are $R_q$ and
\[
 M_0=t\sum_{l=1}^L a_l
    \frac{\binom ql\binom{2b}l}{\binom bl}
    \frac{\binom bq}{\binom{2b-2}q}.
\]
Indeed the unnormalized polynomial at maximal shifts is $z\fall{z+2b-1}q$. Apply the falling-factorial binomial identity to $(z-1)+2b$ and use $z\fall{z-1}j=\fall z{j+1}$, then divide by $D=\binom{2b-2}q/\binom bq$.

The coefficient of $\rho_i$ replaces $1+C_i$ by $C_i$. On evaluating at $z=b+k$ this multiplies the reference by $(b+k+1)/P_i=T_i g_i$. The amount spent on this coefficient is at most $M_0$, since subtracting the coefficient from the constant polynomial leaves a product in the cone. The retained coefficient is also nonnegative, so we may replace $\rho_i$ by $x_i/T_i$ before bounding it below. With $c_0=(h+3b-3)/(h+b-1)$ we have $1/T_i\le c_0g_i$. Thus
\begin{equation}\label{eq:retainedline}
 \frac{A-M}{D}\ \ge\ R_q-M_0+(R_q-c_0M_0)Z,\qquad
 Z=\sum_{i=2}^b g_i x_i.
\end{equation}
Here the linear estimate holds simultaneously for all the marks. Since $g_i$ and $x_i$ are decreasing, rearrangement gives $Z\ge G_l(0)X_l$ for each $l$. By \eqref{eq:negline} and \eqref{eq:retainedline} the left side of \eqref{eq:marks} is at least $H+JZ$, where
\[
 H=R_q-M_0+\sum_{l=1}^L U_l(1+yJ_l),\qquad
 J=R_q-c_0M_0-\sum_{l=1}^L\frac{U_lJ_l}{G_l(0)} .
\]

Use $L=h-8$. The following lower bounds are uniform over the listed widths on each line. The first numerical column after $y$ verifies \eqref{eq:subtop} together with $R_2>4$.
\[
\begin{array}{c|lccrr}
h& b&y&R_{b-3}&H&J\\\hline
11&11&1&5.14&1.174&.150\\
12&13,15,17&1.5&5.16&1.019&.017\\
13&17,19,21&2.5&7.28&1.049&.037\\
14&21,23,25&4&9.85&1.042&.088\\
15&25,27,29&5.5&12.93&1.100&.093\\
16&29,31,33&7&16.57&1.202&.082\\
17&33,35,37&9&20.81&1.268&.101
\end{array}
\]
For instance at $(h,b)=(12,13)$ the two initial terms $R_q-M_0,R_q-c_0M_0$ exceed $.48280,.44766$. The four summands in $H$ exceed $.11887,.14947,.15200,.11594$ and those subtracted in $J$ are below $.11340,.13021,.11055,.07649$. The same rational products above give every line. Thus $H\ge1$ and $J\ge0$, proving \eqref{eq:marks}. All widths outside the proposed bounds have now been covered. Averaging on each type and then over the types proves \eqref{eq:rowtest} and the proposition.
\end{proof}

\section{A single comparison across the two growth regimes}\label{sec:envelope}
Assume from now on that $\lambda$ has height $h\ge13$, contains the square $(h^h)$, and satisfies Proposition \ref{prop:width} through height 24 and $w<100h/37$ otherwise. The bound on the latter range is proved in Appendix \ref{app:ends}. Write
\[
 H=h^2,\qquad z=(n-H)/H,\qquad p=1+z,\qquad v=m/H,\qquad q=p-v .
\]
These variables are local to the comparison. In particular $H$ is now the area of the square. The idea is to bound the ratio excess by $v$ times an increasing concave function. The early part is determined by a marked label, the late part by the exterior boxes. Only the join and the two ends will need to be checked.

Use the following data. The column $h_0$ is the lower end of a height range, ending just before the next distinct $h_0$. The last three lines refer to all $h\ge25$, split by $z$ with either line permitted at a common endpoint. Take $p_i=1+z_i$. The parameter $t$ is an upper bound on $w/h-1$, and $Ch$ is an upper bound on $w-1$.
\begin{equation}\label{eq:rates}
\begin{array}{c|rccrr|rrrr}
 &h_0&z_0&z_1&t&C&a&b&u&B\\\hline
 1&13&0&.231&.231&15/13&.041&1.55&.186&.86\\
 2&14&0&.429&.429&19/14&.100&1.73&.222&.70\\
 3&15&0&.60&.60&23/15&.160&1.925&.241&.55\\
 4&16&0&.75&.75&27/16&.220&2.40&.234&.36\\
 5&17&0&.883&.883&31/17&.270&3.00&.230&.16\\
 6&18&0&1&1&41/21&.320&3.80&.216&0\\
 7&22&0&1.25&1.25&53/24&.430&6.60&.195&0\\
 8&25&0&.15&1.703&2.703&.175&17.4&.134&0\\
 9&25&.15&.35&1.703&2.703&.465&11.5&.197&0\\
 10&25&.35&1.703&1.703&2.703&.645&7.60&.242&0
\end{array}
\end{equation}
Define $D=a+bu$, $A=D-Bu$ and
\[
 d(v)=\min(a+bv,A+Bv),\quad P(v)=v d(v),\quad
 r_m=1-m/n+P(m/H),\quad \bar b_0=1,\quad \bar b_{m+1}=r_m\bar b_m .
\]
Put $b_m=\fall nm R_m/n^m$ with $R_m$ as in \eqref{eq:V}. The notation $b$ without a subscript is a slope in \eqref{eq:rates}.
\begin{thm}\label{th:comparison}
For every $0\le m\le n$,
\begin{equation}
 b_m\le e^{.8}\bar b_m,\qquad
 b_m\le\bar b_m\quad(m\le n/2).
\end{equation}
\end{thm}

\subsection{The cost of a second moment}
In the notation of \eqref{eq:second}, now at size $r=m-1$, let $y=y_b$ and $\mathcal B=B_b$ on an individual branch. For the local calculation write $c=C^2/4$ and
\[
 \rho=c(c-2q)_+,\qquad \beta=f(C^2-2q)_+,\qquad
 f=\begin{cases}4/3&\text{lines 1--4},\\1.18&\text{lines 5--10}.\end{cases}
\]
For $0<v\le u$ the useful inequality is
\begin{equation}\label{eq:pointcost}
 (\mathcal B-N)^2\le N^2+H^2\rho+H\beta y^2,\qquad N=n-m+1 .
\end{equation}
Here the positive part in $\rho$ allows the ratio $C^2/q$ to exceed eight. To see this put $s=|y|/(Ch)$, $l=\mathcal B/(C^2 H)$ and $e=2q/C^2$. We have $0\le s,l\le1$, $l\le1/4+s^2$ by the unresolved variance estimate of Section 7. As $N\ge Hq$, it suffices to prove
\[
 l(l-e)\le\tfrac14(\tfrac14-e)_+ + f(1-e)_+s^2.
\]
For $e\ge1$ there is nothing to prove. For $f=4/3$ take the chord of the increasing convex function $x\mapsto[x(x-e)]_+$ between $1/4$ and $1$ and use $l-1/4\le s^2$.

For the smaller coefficient retain the asymmetric spectral interval $[-(h-1),Ch]$ of $Y_j$. Its endpoint chord gives $l\le\alpha+(1-\alpha)s$ whenever $\alpha\ge (h-1)/(Ch)$. The table gives such an $\alpha$, a lower bound $e_0\le e$, and a split $s_0$.
\[
 \begin{array}{c|ccc}
 \text{lines}&\alpha&e_0&s_0\\\hline
 5,6&.52&.40&.813\\
 7&.46&.32&.803\\
 8,9,10&.38&.23&.785
 \end{array}
\]
For $s\le s_0$ take the previous chord only up to $1/4+s_0^2$. For $s\ge s_0$ use the asymmetric chord. With $l=\alpha+(1-\alpha)s$, $l(l-e_0)/s^2$ decreases because both factors $l/s,(l-e_0)/s$ decrease. Also $l(l-e)/(1-e)$ decreases in $e$ for fixed $l$. Thus for both parts it suffices to check
\[
 l_0(l_0-e_0)<1.18(1-e_0)s_0^2,\qquad
 l_0=\max(1/4+s_0^2,\alpha+(1-\alpha)s_0),
\]
which holds in the three lines. This proves \eqref{eq:pointcost}.

\subsection{Before the join}
Write $Y_m=(1-m/n)x_m$, so $b_{m+1}/b_m=1-m/n+Y_m$. We prove by induction that $Y_m\le P(v)$ when $v\le u$. For the observed square and excess $zH$, the mean extra column beyond $h$ is at most $(ht+1)/2$, by decreasing column heights. The mean row of an extra cell is at least $(1+hz/t)/2$ by the sum of squares of those heights, padding the bound on their number to $ht$. Hence $n\delta/h^3\le L=z(2+t-z/t)$. For $z=0$ use zero. In the notation of \eqref{eq:second} Lemma \ref{lem:unseen} gives
\[
 |F_y|/h\le U(v)=\frac{L+v(1-v)}{p-v}.
\]
Indeed there the observed size is $m-1$ and $U$ increases, since
\[
 U(v)=v+z+\frac{L-zp}{p-v},\qquad L-zp=z(1+t)(1-z/t)\ge0 .
\]
Using \eqref{eq:second}, \eqref{eq:xr} and \eqref{eq:pointcost} gives
\begin{equation}
 (1+x_{m-1})p q\,Y_m/v
 \le U(v)^2+v(1+\rho/q^2)+\beta x_{m-1} .
\end{equation}
At $m=1$ this follows also from the transposition identity. Since $x_0=0$, the induction assumption gives $x_{m-1}\le p v d(v)/q$. The term that could prevent the induction closes by completing a square,
\[
 (\beta-p q d(v))_+\,x_{m-1}\le v\beta^2/(4q^2).
\]
It remains to show
\begin{equation}\label{eq:scalarjoin}
 p q(a+bv)-U(v)^2
 \ \ge\ v\left(1+\frac{\rho+\beta^2/4}{q^2}\right).
\end{equation}
The left side is concave in $v$ because $U$ is nonnegative increasing convex. The parentheses increase, so freeze them at $v=u$. Only $v=0,u$ remain.

Here and below we give short arithmetic details for the endpoint checks. At zero, maximize $L/p^2$ at $z=t(2+t)/(t^2+2t+2)$ clipped to $[z_0,z_1]$. Its square is below $a$ in each line. At $u$, freeze $\rho$ at $z_0$ and remove the positive part from $\beta$ before squaring, except on line 1 where $\beta=0$. On multiplying by $q^2$ the polynomial to check is
\[
 T(z)=Dp(p-u)^3-[L+u(1-u)]^2
 -u\left[(p-u)^2+c(c-2(p_0-u))_+
       +\frac{f^2}{4}(C^2-2(p-u))^2\right],
\]
with the last term omitted on line 1. There is a uniform sign check. Split $[z_0,z_1]$ at $.4z_1$ on lines 1--4 and use it whole on the other lines. On each resulting interval $[l,r]$ expand
\[
 T(l+(r-l)y)=\sum_{j=0}^4t_j y^j,\qquad
 c_i=\sum_{j=0}^i\frac{\binom ij}{\binom4j}t_j .
\]
The identity $T(l+(r-l)y)=\sum_{i=0}^4c_i\binom4i y^i(1-y)^{4-i}$ makes positivity immediate for $0\le y\le1$. For ease of checking, lower bounds on the five $c_i$ taken together, in order of the lines, are
\[
 .008,\quad .001,\quad .009,\quad .001,\quad .015,\quad
 .009,\quad .020,\quad .041,\quad .048,\quad .100.
\]
For instance on the second interval of line 2 the smallest is $c_1=T(l)+(r-l)T'(l)/4>.00138$. All bounds follow by expanding the displayed products. This proves the induction.

\subsection{After the join}
Set $k=\max(t+t^2/4,2t+t^2/8-1)$, $\gamma_0=1-2/h_0^2$. From the exterior estimate \eqref{eq:G8} we want the trial excesses to satisfy
\[
 n(n-m)P(m/H)+nm P((m-1)/H)
 \ge m(m-1+j)+j(K-j),
\]
where $j=zH$ and $K\le kH$ is as in Theorem \ref{th:edge}. As $P((m-1)/H)\ge(1-1/m)^2P(m/H)$, it suffices for $v\ge u$ that
\[
 \gamma_0 p^2(A+Bv)\ge v+z+z(k-z)/v.
\]
The right side is convex in $v$, so check $u,p$. At $u$ the difference is the quadratic
\[
 \gamma_0D(1+z)^2-u-z-z(k-z)/u .
\]
In order down \eqref{eq:rates} its minima on the indicated intervals exceed
\[.018,.018,.015,.016,.049,.031,.075,.089,.116,.113\]
respectively, by clipping the vertex to $[z_0,z_1]$. At $p$ multiply by $p$ to obtain
\[
 \gamma_0 p^3(A+Bp)-1-(3+k)z-z^2 .
\]
Cubic and quartic coefficients are nonnegative. The quadratic truncation has minimum greater than $.015$ on $z\ge0$ throughout, by completing the square.

\subsection{Why switching between inequalities is legitimate}
Put $U_m^*=b_m/\bar b_m$ and $\epsilon_m=U_{m+1}^*/U_m^*-1$. We have $\epsilon_0=0$ and $\epsilon_m\le0$ through the join. Thus for every $1\le m<n$, using the feedback inequality after the join,
\[
 (n-m)r_m\epsilon_m+m r_{m-1}\epsilon_{m-1}\le0 .
\]
It would be incorrect to substitute an upper bound in the second term. Instead write $a_m=m r_{m-1}/((n-m)r_m)$. We obtain
\[
 U_{m+1}^*\le U_m^*-a_m\frac{U_m^*}{U_{m-1}^*}(U_m^*-U_{m-1}^*)
 \le (1-a_m)U_m^*+a_m U_{m-1}^* .
\]
We will use the following inequalities from \eqref{eq:rates}
\begin{equation}\label{eq:minr}
 r_m>.78,\qquad |r_m-r_{m-1}|\le.014,\qquad
 \frac{(1+t/2)^2}{p r_m}<2.12\quad(m/n\ge.497).
\end{equation}
For the first and last minimize $1-x+P(p_0 x)$ for $x\in[0,1]$ and $x\in[.497,1]$ respectively. Just minimize the two quadratics separately. Lower bounds on the second interval are, in order,
\[.799,.839,.883,.938,1.001,1.069,1.356,1.748,2.063,2.169.\]
For the middle inequality use $\max(a+2bu,A+2Bp_1)/h_0^2<.014$ and $1/n<.006$. In particular for $m\le(n-1)/2$ we have $(n-m)r_m-m r_{m-1}\ge(n-2m)r_m-m/n>0$. The last convex comparison proves $U_j^*\le1$ for $j\le\lceil n/2\rceil$.

For the full range let $\theta_m=a_m/(1+a_m)$ and $\theta_0=0$. These numbers are increasing. Indeed the ratio test for $a_m$ reduces to
\[
 \frac{r_{m-1}r_{m+1}}{r_m^2}
 \le\left(1+\frac b{H^2 r_m}\right)^2
 \le1+\frac4n\le\frac{(m+1)(n-m)}{m(n-m-1)} .
\]
The first inequality uses the arithmetic mean and whichever quadratic is active at $m$. The next uses $b\le17.4$, $n\le2.703H$ and $H\ge169$. Also $|\theta_m-m/n|\le.014/(4\cdot.78)$ by direct subtraction, so $0\le\Delta_m=\theta_{m+1}-\theta_m<.016$.

We can now prevent the logarithmic errors from accumulating by proving
\[
 \log U_k^*+(1-\theta_k)\epsilon_k\le .016\theta_k\qquad(k<n).
\]
It holds at zero. To advance one step, add $\log(1+\epsilon_k)$ and use $(1-\theta_{k+1})\epsilon_{k+1}\le-\theta_{k+1}\epsilon_k$. The error is at most
\[
 \log(1+\epsilon_k)-(1+\Delta_k)\epsilon_k
 \le \Delta_k-\log(1+\Delta_k)\le\Delta_k^2\le .016\Delta_k .
\]
The first bound maximizes over $\epsilon_k>-1$, the next uses $\log(1+x)\ge x/(1+x)$. Finally if $k+1>\lceil n/2\rceil$, \eqref{eq:minr} and the rectangular upper rate give $1+\epsilon_k\le 2.12$. Thus $\log(1+\epsilon_k)-(1-\theta_k)\epsilon_k\le\log 2.12$, since the left side is nonpositive for negative $\epsilon_k$. Adding this to the inductive bound gives $\log U_{k+1}^*\le\log 2.12+.016<.8$. This proves Theorem \ref{th:comparison}.

\section{From the return probability to a character estimate}\label{sec:cycles}
We use $T=5.2$, $c=.055$ in this and the following sections. A subscript $a$ on a cycle coefficient now refers to a \emph{number of nontrivial cycles}. The letters $a,b$ inside the function $d$ still denote the two parameters in \eqref{eq:rates}.

\subsection{The cost of using distinct labels}
For a cycle type $\mu$ without singletons let $k=|\mu|=2a+l$ and pad with $n-k$ singletons. In $B_{\rm mat}=\I+F$ of Section 5 write $W_\mu$ for the sum of monomials of this type. Put $D_0=\lfloor n/2\rfloor$, $N=n-2a$, and
\[
 M_a=\fall{D_0}a/D_0^a,\qquad
 b_{N,l}^2=\frac{N^{2N}}{(N+l)^{N+l}(N-l)^{N-l}},
 \qquad 0^0=1 .
\]
Here is where the matrix norm and distinctness of labels enter. We claim
\begin{equation}\label{eq:matching}
 z_\mu |W_\mu|\le E^a M_a T^l b_{N,l}.
\end{equation}
Fix a list of the $a$ cycle lengths, a root $r_i$ for each cycle, and its first partner $g_i$. The $2a$ labels are distinct. Each cycle of length $d$ makes $d-2$ more moves before closing, so there are $l$ moves in total. Choose once and for all an order of these moves, preserving the order within each cycle. Summing over all roots, partners and fresh labels gives $z_\mu W_\mu$. Indeed each cycle has one choice of root per vertex, and cycles of equal length can be assigned to their positions in any order.

\lead{Erasing a label.} With the roots fixed let $g$ now denote the current endpoints and let $S$ be a set of still available labels. Put $H$ equal to the scaled Gram minus $(T/2)\I$. Thus $\|H\|\le T/2$ and $H_{ij}=F_{ij}$ for $i\ne j$. A move of path $i$ acts on functions by
\[
 (L_i f)(g,S)=\sum_{q\in S}H_{g_i q}\, f(g^{i\to q},S\setminus\{q\}),
\]
where $g^{i\to q}$ replaces just $g_i$ by $q$. On the full counting space of all tuples and subsets, $\|L_i\|\le T/2$. Fix $S$ and the other coordinates. Summing the squared modulus in $g_i$ costs at most $(T/2)^2$ times the sum of the squared input values over $q\in S$. Now $(S,q)\mapsto(S\setminus\{q\},q)$ is injective. Summing over the fixed data proves the norm bound.

\lead{What it costs to erase.} For an admissible $g$ let $P_g$ be the $N$ labels outside the roots and endpoints and let $p(g)=\prod_i F_{r_i g_i}$. Choose $x,y\ge0$ with $x^2+y^2=1$. Use the two vectors
\[
 u(g,S)=p(g)x^{|S|}y^{N-|S|},\qquad
 v(g,S)=\overline{p(g)}y^{|S|}x^{N-|S|},
\]
zero unless $g$ is admissible and $S\subseteq P_g$. Both have squared norm $\sum_g |p(g)|^2$ over admissible $g$. Contract $u$ bilinearly with $L_{i_1}\cdots L_{i_l}v$. Along every term the choices are distinct and never return to a previous endpoint or root. The final factor $\overline{p}$ closes the cycles. For a fixed path system the initial $S$ must contain the $l$ extra labels, and any subset of the other $N-l$ may be included. The sum of the two endpoint weights multiplied together, omitting $p,\bar p$, is
\[
 2^{N-l}x^{N+l}y^{N-l}=x^{2l}(2xy)^{N-l}.
\]
Thus the modulus of the sum at fixed roots is bounded by $(T/2)^l\sum_g |p(g)|^2$ divided by this scalar. For $N>0$ take $x^2=(N+l)/(2N)$. The prefactor is $T^l b_{N,l}$, including $l=N$ with our convention. At $N=0$ there are no moves.

\lead{The matching loss.} The remaining sum over $r,g$ is the weight of ordered directed matchings on $a$ edges with edge weights $|F_{ij}|^2$ totaling $E$. Any two incident edges never occur together, so the expression is affine along redistributions of their combined weight. Move it to the better endpoint and repeat. The support reduces to a matching of size at most $D_0$. The elementary symmetric mean inequality on $D_0$ weights, padding by zeros, gives $E^a M_a$.

For a direct verification let $P_k$ sum the products on ordered samples of $k$ distinct sites of weights $w_i$ totaling $E$. Let $H_j$ be the same sum with the weight in slot $j$ multiplied in again. Then $EP_k=P_{k+1}+\sum_{j=1}^k H_j$ and $P_{k+1}\le(D_0-k)H_j$. To see the latter, swap slot $j$ and the extra slot, using $2xy\le x^2+y^2$ on their weights. By symmetry the two squared terms give the same sum. This gives $D_0 P_{k+1}\le(D_0-k)EP_k$, proving \eqref{eq:matching} by iteration.

Define
\[
 C_a=M_a\sum_{\ell(\mu)=a,\ |\mu|\le n}
       \frac{|\psi_\lambda(\mu)|}{z_\mu}T^l b_{N,l},\qquad
 D_a=\frac{a! C_a}{c^a}\quad(a\ge1).
\]
Here and below all listed parts are at least two. Thus $D_\lambda(B_{\rm mat})\le 1+\sum_{a\ge1}D_a(cE)^a/a!$. Set
\[
 G(x)=\sum_{j\ge0}\frac{2x^j}{j+2}
     =\frac{2[-\log(1-x)-x]}{x^2}\quad(0<x<1),\qquad G(0)=1 .
\]
For $s>0$, $y=1-2a/n>0$, $s\le n$ and $sy>T^2$, put
\[
 L_a(n,s)=a\log\frac{2c^2s^2}{G(T^2/(sy))}-\log a!+\tfrac12\log y .
\]
We have
\begin{equation}\label{eq:cycleCS}
 D_a^2\le (\V_\lambda(s/n)-1)e^{-L_a(n,s)} .
\end{equation}
Indeed order the $a$ cycles to see that the sum of $1/z_\mu$ at given $a,l$ is $[x^l]G(x)^a/(2^a a!)$. Cauchy--Schwarz with first squared terms $\fall nk(s/n)^k|\psi_\lambda(\mu)|^2/z_\mu$ costs at most $\V-1$ by \eqref{eq:V}. The other squared sum, including normalization, is
\begin{equation}\label{eq:other}
 \frac{a!}{(2c^2s^2)^a}
 \frac{M_a^2 n^{2a}}{\fall n{2a}}
 \sum_{l=0}^N ([x^l]G(x)^a)\frac{b_{N,l}^2}{\fall Nl}
 \left(\frac{nT^2}s\right)^l .
\end{equation}
The matching fraction is at most $\prod_{i<a}(n-2i)/(n-2i-1)\le1/\sqrt y$ by squaring and telescoping. At $N=0$ the estimate $2\sqrt n$ holds by isolating the last factor. For $N>0$, $b_{N,l}^2 N^l\le\fall Nl$ by integrating the decreasing function $\log(1-x/N)$ and using $(1+v)\log(1+v)\ge v$. Extending the positive series proves \eqref{eq:cycleCS}.

\subsection{A comparison parametrized by the mean}
Put $Z(x)=\log\bar{\V}(x/n)$ where
\[
 \bar{\V}(x/n)=(1-x/n)^n\sum_{m=0}^n\bar b_m
           \frac{(x/(1-x/n))^m}{m!}.
\]
The analogous formula with $b_m$ is exact. Thus $\log\V_\lambda(x/n)\le Z(x)+.8$ by Theorem \ref{th:comparison}. We will improve the additive cost at two small samples.

In the probability law proportional to these summands with $\bar b_m$, write $\mu=\E m$, $V=\Var m$. Lower $r_n$ to zero just for this index shift. With $0<x<n$ one gets
\[
 \mu=\frac{x}{1-x/n}\E r_m,\qquad
 V=\mu+\frac{x}{1-x/n}\operatorname{Cov}(m,r_m),\qquad
 Z'(x)=\frac{\mu/x-1}{1-x/n}.
\]
Restoring $r_n$ increases the first two right sides, since $n-\mu\ge0$. Write
$L=\max(a+2bu,A+2Bp_1)$ for the upper bound on the slopes of $P$. Subtracting the value of $r$ at the real point $\mu$ in the covariance gives
\[
 \mu\le x(1+\E P(m/H)),\qquad (1-xL/H)V\le (1-x/n)\mu .
\]
Consequently either pair $(a',b')=(a,b),(A,B)$ gives
\begin{equation}\label{eq:meanstep}
 \mu\le x\left[1+\frac{\mu}{H}
     \left(a'+b'\frac{\mu+K}{H}\right)\right]
 \qquad\text{if }K>0,\quad KxL/H\le K-1 .
\end{equation}
For $b'=0$ there is no condition on $K$. The shift by $K$ accounts for the difference between the ordinary mean and the mean after weighting by $m$.

\lead{A reference curve.} Set $H_0=h_0^2$. Take $N_0,K>0$ and define
\[
 g(v)=\alpha v+\beta v^2,\qquad \alpha=(a'+b'K/H_0)/H_0,\quad
 \beta=b'/H_0^2,\qquad X(v)=\frac{v}{1+g(v)} .
\]
For a piece ending at $M$ require
\begin{equation}\label{eq:piece}
 \beta M^2<1,\qquad X(M)<N_0,\qquad
 KX(M)L/H_0\le K-1\quad\text{if } b'>0 .
\end{equation}
Take a scale $\tau>0$ with $\tau H_0\le H,\ \tau N_0\le n$. Then $X$ increases on $[0,M]$, and $x=\tau X(v)$ is admissible in \eqref{eq:meanstep}. Put $w(v)=\mu(x)/\tau$. Since $H_0\le H$, we have
\[
 w\le X(v)\big[1+(\tau H_0/H)g(w)\big]\le X(v)[1+g(w)] .
\]
Thus $(w-v)(1-\beta v w)\le0$. In fact $w(v)\le v$ throughout. Otherwise $\beta v w(v)\ge1$ at a point with $w(v)>v$. By continuity from zero, with this $v$ held fixed, $\beta v w(t)$ takes a value strictly between $\beta v^2$ and $1$ at some $0<t<v$. Then $w(t)>v>t$ but $\beta t w(t)<1$, a contradiction. Returning to the first inequality gives
\begin{equation}\label{eq:scaleZ}
 \frac{\dd}{\dd v}Z(\tau X(v))
 \le \tau^2\frac{g(v)X'(v)}{1-X(v)/N_0}.
\end{equation}

\lead{The primitive.} Write $r(v)=1+g(v)-v/N_0>0$ and
\[
 B_0(v)=v[1-\log r(v)]+N_0\log[1-X(v)/N_0].
\]
Direct differentiation gives $B_0'(v)=g(v)X'(v)/(1-X(v)/N_0)-\log r(v)$. On a piece $[l,m]$ let
\[
 \bar r_{l,m}=1+(\alpha-1/N_0)(l+m)/2+\beta(l^2+lm+m^2)/3 .
\]
This is the average of $r$. Integrate \eqref{eq:scaleZ} and use the tangent to $\log$ at that average. Use the first pair up to $v_0=H_0u-K>0$ and the second thereafter. At $v_0$ the two curves and their $B_0$ values agree. Each pair can be tested from zero to the end of its own piece. Thus at the last endpoint $M$, with $X=X(M)$,
\begin{equation}\label{eq:integrated}
 Z(\tau X)\le \tau^2 J,\qquad
 J=B_0(M)+\sum_{[l,m]}(m-l)\log\bar r_{l,m}.
\end{equation}
The sum has at most two terms. If $M\le v_0$, the first curve alone suffices. This proof needs neither the solution of a quadratic equation nor numerical integration.

\subsection{Six samples for the cycle count}
\begin{prop}\label{prop:few}
For the shapes under consideration,
\[
 D_a\le1\quad(1\le a\le\delta_h n),\qquad
 \delta_h=\begin{cases}.11&13\le h\le24,\\ .125&h\ge25.\end{cases}
\]
\end{prop}
\begin{proof}
We write $a$ again for the number of cycles. Take $\tau=S/X$. For a fixed sample $S$ it suffices to have $X^2\ge S^2$, $X^2/N_0^2\ge S^2/(p_0H_0)^2$. For a growing sample $S=\sqrt{Qa}$, $l\le a\le r$, $a\le\delta n$, it suffices to have
\begin{equation}\label{eq:scaled}
 \begin{aligned}
 X^2&\ge Q\min(r,\delta p_1H_0),\\
 X^2/N_0^2&\ge Q\min\big(r/(p_0H_0)^2,\ \delta/(p_0H_0),\ \delta^2/l\big).
 \end{aligned}
\end{equation}
Indeed $aH_0^2/H^2$ is at most the first minimum, and $a/n^2$ at most the second. Omit terms containing an infinite right endpoint. These conditions give the two scale inequalities used above.

Here are the six ranges and the required bounds. In the first three columns the row marked $J$ bounds $S^2J/X^2$, and in the last three it bounds $QJ/X^2$. Thus $Z(S)$ is bounded by the indicated number in a fixed column, and by $a$ times that number in a growing column. The row $y_0$ bounds $1-2a/n$ from below. When $h\ge25$ and $a\le62$ we use $a/n\le62/625<.11$. Otherwise the bounds follow from $n\ge169$ and $a\le\delta_h n$.
\begin{equation}\label{eq:Js}
\begin{array}{c|ccc|ccc}
 &1&2\text{--}6&7\text{--}25&26\text{--}62&63\text{--}149&150\text{ and up}\\\hline
 S\ \text{or}\ Q&33&40&64.5&216&172&138\\
 \delta&-&-&-&.11&.125&.125\\
 J&1.18&2.03&9.55&.73&.695&.595\\
 y_0&.988&.928&.78&.78&.75&.75\\
 G_*&2.734&2.169&1.618&1.481&1.315&1.207
\end{array}
\end{equation}

\lead{Rational checks.} For $x>0$ define
\begin{equation}\label{eq:lograt}
 U(x)=\frac{(x-1)(6x^4+481x^3+1881x^2+1281x+131)}{30q(x)},
 \qquad q(x)=5x^4+40x^3+60x^2+20x+1 .
\end{equation}
Then $-U(1/x)\le\log x\le U(x)$, since $(U-\log)'=(x-1)^9/(xq(x)^2)$ and the difference vanishes at one. The following entries specify every substitution in \eqref{eq:piece} and \eqref{eq:integrated}. In the first three pairs use the common $N_0$ in the second column. For the last three use the displayed triples. All entries are exact. To check the $J$ row use $U$ for logs with positive coefficients and $-U(1/x)$ for the log with negative coefficient.
\begingroup\scriptsize\setlength{\tabcolsep}{2.55pt}
\begin{center}
\begin{tabular}{rr|rr|rr|rr|rrr|rrr|rrr}
\toprule
 & &\multicolumn{2}{c|}{$33$}&\multicolumn{2}{c|}{$40$}&\multicolumn{2}{c|}{$64.5$}&\multicolumn{3}{c|}{$216$}&\multicolumn{3}{c|}{$172$}&\multicolumn{3}{c}{$138$}\\
 & $N_0$ & $K$&$M$&$K$&$M$&$K$&$M$&$K$&$N_0$&$M$&$K$&$N_0$&$M$&$K$&$N_0$&$M$\\
\midrule
1&169&1.81&35.49&2.19&44.25&7.87&85.56&20.6&221&106.43&10.54&323&92.08&5.29&499&75.41\\
2&196&1.65&35.57&1.91&44.49&4.29&81.55&32.9&257&131.98&12.88&375&111.91&5.76&579&91.42\\
3&225&1.5&35.48&1.67&44.37&2.83&80.56&13.44&291&144.71&8.37&425&130.27&4.74&657&107.71\\
4&256&1.34&35.6&1.45&44.53&1.98&81.15&4.74&338&165.79&4.01&475&151.24&3.06&733&125.9\\
5&289&1.24&35.66&1.3&44.61&1.59&82.32&2.86&396&191.28&2.62&523&175.14&2.24&808&146.15\\
6&324&1.25&35.75&1.32&44.76&1.52&83.46&1.52&427&195.31&1.52&571&201.98&1.52&881&168.43\\
7&484&1.26&35.23&1.34&43.79&1.67&81.49&1.79&522&196.32&1.79&740&334.7&1.79&1143&266.77\\
8&625&1.35&35.22&1.45&44.07&1.95&87.01&1.95&625&215.95&1.95&670&247.91&1.95&928&201.2\\
9&718&1.36&35.11&1.48&43.62&2.07&81.26&2.78&718&234.06&2.78&778&327.25&2.78&1006&255.1\\
10&843&1.3&35.01&1.39&43.3&1.81&77.33&2.89&843&214.3&2.89&1002&440.17&2.89&1423&531.02\\
\bottomrule
\end{tabular}
\end{center}
\endgroup
For example the first line at $64.5$ gives $v_0=23.564$, $64.50<X<64.52$ and $64.5^2J/X^2<9.511$. These substitutions depend only on the coefficients in \eqref{eq:rates}.

\lead{The small tail correction.} At $S=33,40$ the additive cost $.8$ in passing from $Z$ to $\log\V_\lambda$ can be reduced to $.02,.15$, respectively. In the tilt with the actual $b_m$, write $\pi_m$ for the probability weights. The rectangular rate bound gives
$(m+1)\pi_{m+1}\le rn\pi_m$ with $r=.31,.39$ respectively, by checking
$S(1+t/2)^2\le r(p_0H_0-S)p_0$ in \eqref{eq:rates}. Thus $P(z)=\sum\pi_m z^m$ satisfies $P'\le rnP$ at $z\ge1$. Take $z=1.6,1.28$ respectively. For $\ell=.02,.15$,
\[
 \Pr(m>n/2)\le e^{n[r(z-1)-(\log z)/2]}\le 1-e^{-\ell}.
\]
For the last inequality $169[(\log z)/2-r(z-1)]$ exceeds $16x$ with $x=.4,.14$, respectively, and $\ell(1+x)^{16}\ge1+\ell$. The portion up to half is dominated term by term by the comparison series. This proves the stated correction.

\lead{Closing the six intervals.} Bound $G(T^2/(Sy_0))$ by the row $G_*$ in \eqref{eq:Js}. Its series is increasing, so in the growing columns use $S\ge74.9,104,143.8$ respectively. Each check uses $-U(1/x)$ for the log in the formula for $G$.

For the fixed columns use $\log\V_\lambda\le f$ with $f=1.2,2.18,10.35$. Take the respective triples
\[
 (R,B,m)=(1.007,1.823,2),\ (1.039,1.725,4),\ (1.133,1.91,16).
\]
Then $R^2y_0\ge1$ and $f\le-mU(1/B)$. By \eqref{eq:cycleCS} the required upper bound for $D_a^2$ is
\[
 (B^m-1)R\,a!\left(\frac{G_*}{2c^2S^2}\right)^a .
\]
Successive ratios increase, so its maximum is at an endpoint. Substitution gives upper bounds $.971,.820,.880$, respectively.

For the growing columns let $k$ denote the number in the $J$ row. Stirling's bound $\log a!\le a(\log a-1)+.5\log a+.94$ for $a\ge5$ follows by comparing the decreasing Stirling ratio to its value at five. By \eqref{eq:cycleCS} it is enough that
\[
 a[k-1+\log(G_* /(2c^2Q))]+1.74+\tfrac12\log(a/y_0)\le0.
\]
The tangent at the left endpoint $l$ is negative there and has negative slope. To check both signs use $U$ and bound $\log(l/y_0)$ by $U(l/(2^j y_0))+.6932j$, with $j=5,6,7$ respectively. This completes the proof.
\end{proof}

\section{Many cycles and the energy comparison}\label{sec:tail}
For a positive fraction of nontrivial cycles, color every label independently in one of two colors. Monochromatic cycles receive a weight that pays for their number. A separate Gaussian trial measure handles large $E$.

\subsection{An upper bound for the two-color sum}
Let $d_h(\lambda)=s_\lambda(1^h)$ be the dimension of the polynomial unitary module in dimension $h$. We have
\begin{equation}\label{eq:W}
 \sum_{\pi\in S_n} 2^{\#\text{nontrivial cycles}(\pi)-|\supp\pi|}
        |\psi_\lambda(\pi)|^2
 \le \mathcal W:=\frac{n!}{2^n}\binom{h+w}{h}
                \left(\frac{d_h(\lambda)}{f^\lambda}\right)^2 .
\end{equation}
Indeed the power of two on the left is the probability that $\pi$ fixes a uniform two-coloring. Restriction to the product of the two symmetric groups and orthogonality express the sum as
\[
 \frac{n!}{2^n(f^\lambda)^2}\sum_{\alpha,\beta}(c_{\alpha\beta}^\lambda)^2
\]
with Littlewood--Richardson multiplicities. For fixed $\alpha$ we in fact have $\sum_\beta c_{\alpha\beta}^\lambda\le d_h(\lambda)$. To see this, use the irreducible $GL_h$ modules $V_\tau$ of these types. All shapes concerned have at most $h$ rows. By tensor adjunction, $c_{\alpha\beta}^\lambda$ is the multiplicity of $V_\beta$ in $\operatorname{Hom}(V_\alpha,V_\lambda)$. Each copy supplies one independent highest vector. As a map $F$, such a vector satisfies $E F=F E$ for every strictly upper triangular $E$ acting in the two modules. Evaluation on a fixed lowest vector of $V_\alpha$ is injective on their span, since repeated applications of these $E$ generate $V_\alpha$ from that vector. This gives the asserted bound, hence $\sum_\beta(c_{\alpha\beta}^\lambda)^2\le d_h(\lambda)^2$. There are at most $\binom{h+w}h$ possible subdiagrams, which gives \eqref{eq:W}.

For each of the lines of \eqref{eq:rates}, let $\delta=\delta_h$ be the corresponding cycle fraction of Proposition \ref{prop:few}. The bound we need is
\begin{equation}\label{eq:Ucolor}
 \frac{\log\mathcal W}{n}\le U+\delta\log(n/h_0^2)
\end{equation}
with the constants $U$ below. To verify it use the hook-content identity $d_h(\lambda)/f^\lambda=\prod_{e\in\lambda}(h+c_e)/n!$. On the square the factors are the $i+j-1$ for $1\le i,j\le h$. Then
\[
 2\sum_{1\le i,j\le h}\log\frac{i+j-1}{h}
 \le (4\log 2-3)h^2+.23(1+\log(2h)).
\]
Here is a discrete proof. For $P(x)=x^2\log x$ with $P(0)=0$, at each integer $l\ge1$ we have
\[
 P(l+1)-2P(l)+P(l-1)\ge2\log l+3-.23/l^2.
\]
At $l=1$ use $\log 2>.6931$. Otherwise put $s=1/l\le1/2$. After division by $l^2$ the difference between the two sides is $P(1+s)+P(1-s)-3s^2+.23s^4$. It and its first derivative vanish at zero. Its second derivative $2\log(1-s^2)+2.76s^2$ is nonnegative by $\log(1-v)\ge-v/(1-v)$. The second differences sum to $P(2h)-2P(h)$, while at most $l$ cells have $i+j-1=l$.

Over the extra cells the mean of $(h+c_e)/h$ is at most $m(z)=2+t/2-z/(2t)$ by the same column argument as in Section \ref{sec:envelope}. Use Jensen there. Write $n_0=h_0^2$. Stirling gives $\log n!\ge n(\log n-1)+.5\log n+.918$ and
\[
 \log\binom{h+w}h\le(h+w)\log2-.5\log h-.549 .
\]
For the latter apply the upper bound of Section \ref{sec:cycles} to $(2h)!$, the lower bound to $h!$, then increase $w$ from $h$. Each ratio is at most two. Let
\[
 A=(2+t)\cdot.6932,\qquad
 C=Ah_0-.549-.918+.23(1+.6932)-1.27\log h_0 .
\]
The remaining correction divided by $h^2$ is at most $[C+A(h-h_0)]/h^2\le C/n_0$, since $2C\ge Ah_0$ in every row. This includes the square error and uses $\log n\ge2\log h$. Also $\log(n/n_0)\ge\log(1+z)$. Hence the excess over \eqref{eq:Ucolor} multiplied by $1+z$ is at most
\[
 R(z)=(1+z)\,[1-\log2-U-(1+\delta)\log(1+z)]
        +4\log 2-3+C/n_0+2z\log m(z).
\]
This function is concave on $[0,t]$. The column $J_0$ bounds the tangent at $z_*$ at \emph{both} endpoints $0,t$. Specifically, in $R(z)$ replace $\log(1+z)$ by $\log(1+z_*)$ and $\log m(z)$ by $\log m(z_*)$, then add
\[
 -(1+\delta)(z-z_*)+\frac{z_*(z_*-z)}{t\,m(z_*)}.
\]
For the arithmetic use the rational log bounds of Section \ref{sec:cycles}, writing $\log h_0=4\log2+\log(h_0/16)$ and $.6931<\log2<.6932$. The other columns are used below.
\begin{equation}\label{eq:colortable}
\begin{array}{c|rrrr|rrrr}
 h_0&t&U&z_*&J_0&g&F(\delta)&F(.22)&H(.22)\\\hline
 13&.231&.200&.09&-.0036&1.4&-4.5&-13&-.086\\
 14&.429&.230&.17&-.0047&1.3237&-4.1&-18&-.105\\
 15&.600&.255&.24&-.0018&1.2688&-3.9&-25&-.124\\
 16&.750&.279&.30&-.0011&1.2276&-3.1&-31&-.139\\
 17&.883&.300&.352&-.0003&1.1957&-2.5&-39&-.153\\
 18&1&.3195&.398&-.0001&1.1704&-1.6&-48&-.165\\
 22&1.25&.360&.50&-.0008&1.1071&-8.3&-102&-.232\\
 25&1.703&.440&.65&-.0047&1.0808&-5.6&-122&-.216
\end{array}
\end{equation}
The final line covers the last three lines of \eqref{eq:rates}. This proves \eqref{eq:Ucolor}.

\subsection{The tail in cycle count}
Take $s=n/2$ in \eqref{eq:other} and multiply the first squared summands by $2^a$. By \eqref{eq:W} their sum is at most $\mathcal W$, and the second sum gains $2^{-a}$. For $x=a/n\ge\delta$, $y=1-2x$, $N=ny$, put $d=.78$, $\theta=2T^2/(nd)$. Then $G(\theta)\le g$ by the formula for $G$ at $n=n_0$ and the log bounds above. Integration of the log of the falling product gives
\[
 \log\frac{b_{N,l}^2(nd)^l}{\fall Nl}
 \le N\log N-(N+l)\log(N+l)+l+l\log(nd).
\]
Use $0\log0=0$. The right side is bounded by $n\phi(y)$ with $\phi(y)=d-y+y\log(y/d)$, by the tangent of $u\log u$ at $nd$. It is also bounded by $nd/4$. Indeed for fixed $l$ it decreases with $N\ge l$, and at $N=l>0$ it equals $l[1+\log(nd/(4l))]\le nd/4$. This proves, on $.22\le x\le.5$, the additional upper bound $n[.035+1.25(x-.22)]$. Up to $.35$ use the chord of $\phi(1-2x)$ with $\phi(.56)\le.035$, $\phi(.30)\le.1975$. Thereafter use $d/4=.195$.

Let $q$ denote either applicable bound divided by $n$. The remaining series costs at most $g^a$. Thus, with $R_0=g/(n_0c^2)$, Stirling gives
\[
 \log D_a^2\le n[U+q+x(\log(xR_0)-1)+(\delta-x)\log(n/n_0)]
       +\tfrac12\log(nx)+.94+J
\]
whenever $D_a>0$. Take $J=-\tfrac12\log y$ up to $x=.22$ and $J=\log(2\sqrt n)$ thereafter. Drop the nonpositive term with $\delta-x$.

\lead{Middle interval.} For $\delta\le x\le.22$, use $\log x\le\log\delta+(x-\delta)/\delta$ in the last logarithmic correction. We obtain $(n_0/n)\log D_a^2\le F(x)$, where
\[
 F(x)=n_0[U+\phi(y)+x(\log(xR_0)-1)]
 +\tfrac12[\log(n_0\delta/y)+(x-\delta)/\delta]+.94 .
\]
Indeed if $C_0\ge b\ge0$ then $C_0+b\log(n/n_0)\le(n/n_0)C_0$, and here $b=1/2$. The function $F$ is convex. Both endpoint columns of \eqref{eq:colortable} are at most $-1.5$, giving $D_a<1/2$.

\lead{Upper interval.} For $.22\le x\le.5$ put
\[
 r_0=2.7c=.1485,\qquad I_*(x)=x\log(x/r_0)-x+r_0.
\]
Subtract $2nI_*(x)$, use the affine bound on $q$, and bound $x-x\log x$ by its tangent $.25-x\log .25$. Use $nx\le n/2$ in the correction and the same observation with $b=1$. This gives
\[
\begin{split}
 \tfrac1n\log D_a^2-2I_*(x)\le H(x)={}&U+.035+1.25(x-.22)-2r_0+.25\\
 &+x\log(4R_0 r_0^2)+(\log n_0+.5\log2+.94)/n_0 .
\end{split}
\]
The slope is negative in all eight rows. The last column gives $H(.22)\le-.08$. To reproduce the last three columns write $\log v=j\log 2+\log(v/2^j)$ with $j=-3$ for $xR_0$ and $4R_0r_0^2$, $j=5$ for $n_0\delta/y$, and $j=8$ for $n_0$.

For $0<E\le2.7n$ put $t_a=(cE)^a/a!$ and $b=\lfloor nr_0\rfloor$. We have $\delta n\le b<.22n$. For $a>.22n$ integration of the increasing $\log(t/(nr_0))$ from $b$ to $a$ gives
\[
 \log(t_a/t_b)\le-n I_*(x)+nI_*(b/n),\qquad n I_*(b/n)<.05 .
\]
For the latter use $\log u\le u-1$ to obtain $nI_*(b/n)\le(nr_0-b)^2/(nr_0)$. Thus $D_a t_a/t_b\le e^{.05-.04n}<1/n$ since $n\ge169$. There are at most $n/2$ tail terms and $D_b<1/2$. Together with Proposition \ref{prop:few} this proves
\begin{equation}\label{eq:smallE}
 1+\sum_{1\le a\le n/2}D_a\frac{(cE)^a}{a!}\le e^{cE}
 \qquad(0\le E\le2.7n).
\end{equation}

\subsection{Large energy}
For the scaling of Theorem \ref{th:cap}, we have the additional bound
\begin{equation}\label{eq:largeE}
 \log\per A-L\ge .225 E-.455n .
\end{equation}
To prove it write $u_i=\sqrt{t_i}v_i$, $S=\sum_i u_i u_i^*$, and $z_i=u_i^*Wu_i\in[0,1]$, now without the multiplier of Section 5. We have $\sum z_i=T\Tr W$ and $z_i=1$ for $t_i<1$. In the Gaussian integral for the permanent of the scaled Gram, use the trial covariance $\Sigma=\I+.7S+1.6W$. Jensen after changing density gives
\[
 \log\per A-L\ge\sum_i\big[\log(u_i^*\Sigma u_i)-\gamma\big]
                -\Tr(\Sigma-\I)+\log\det\Sigma .
\]
Here $\gamma$ is Euler's constant. The log of a squared complex Gaussian linear form has this mean, and the last two terms are the expectation of the log density ratio. To see the determinant bound, work in an orthonormal eigenbasis of $\Sigma$. Each diagonal entry $d_i$ of $S$ there belongs to $[0,T]$, and the corresponding eigenvalue of $\Sigma$ is at least $1+.7d_i$. The chord of $\log(1+.7t)$ on $[0,T]$ gives $\log\det\Sigma\ge\log(1+.7T)\Tr S/T\ge .295\Tr S$. No simultaneous diagonalization is implied.

For $t=t_i,z=z_i,e=e_i$ it therefore suffices to check
\[
 \log(t+.7(t^2+e)+1.6z)-.5777-.405t-1.6z/T-.225e\ge-.455.
\]
By concavity take $e=0,t(T-t)$. At $t=1$ take $z=0,1$ as well. For the four corners use the respective lower bounds
\[
 \log 1.7\ge.53,\quad\log 3.3\ge1.19,\quad
 \log 4.64\ge1.534,\quad\log 6.24\ge1.82.
\]
Otherwise $z=1$. At $e=0$ use $\log(1.6+t)\ge .47+.48t$ by the chord between $0$ and $1$. At $e=t(T-t)$ use the two chords of $\log(1.6+4.64t)$ with lower values $.47,1.36,1.82$ at $t=0,1/2,1$. After substitution the first gap is bounded below by $.039+.205t+.225t^2$ and the second by $.039+.205(1-t)+.225(1-t)^2$. The stated logarithm bounds follow from $\underline U$ in Section \ref{sec:matrix}. This proves \eqref{eq:largeE}.

\begin{thm}\label{th:close}
For every shape satisfying the hypotheses of Section \ref{sec:envelope}, ordinary permanental dominance holds at every positive semidefinite Gram matrix.
\end{thm}
\begin{proof}
Write $P(E)$ for the polynomial in \eqref{eq:smallE} and $E_0=2.7n$. If $E=tE_0$ with $t\ge1$, its nonnegative coefficients and degree at most $n/2$ give
\[
 P(E)\le t^{n/2}P(E_0)\le \exp\big(\tfrac n2(t-1)+cE_0\big)
 \le \exp(.225E-.455n).
\]
The last comparison holds at $t=1$ and the right exponent has larger slope. Thus $P(E)\le\exp(\log\per A-L)$ throughout, by \eqref{eq:smallE}, Theorem \ref{th:cap} and \eqref{eq:largeE}. Now use \eqref{eq:matching} and $D_\lambda(A)\le e^L D_\lambda(\I+F)$.
\end{proof}

\begin{cor}\label{cor:full}
The main theorem holds for every $n\ge1$ and every $\lambda\vdash n$.
\end{cor}
\begin{proof}
For a unit Gram with a violation take a violating shape of least height. A single row gives the permanent itself. Appendix \ref{app:short} forces $\lambda_h\ge h$. Proposition \ref{prop:width} gives $h\ge13$ and supplies the width bounds through height 24. Appendix \ref{app:ends} gives $w<100h/37$ for $h\ge25$. Theorem \ref{th:close} contradicts the violation. The diagonal normalization on the first page then gives the general statement.
\end{proof}

\subsection{When is the bound strict?}\label{sec:equality}
\begin{cor}\label{cor:equality}
For $A\succeq0$, equality holds precisely when at least one of the following occurs,
\[
                \lambda=(n),\qquad A\text{ is diagonal},\qquad
                A_{ii}=0\text{ for some }i .
\]
The same criterion holds for any nonzero finite-dimensional ordinary representation, with $\lambda=(n)$ replaced by triviality of the action.
\end{cor}
\begin{proof}
Each case gives equality directly. For the converse take nonzero Gram vectors with at least one nonorthogonal pair. We prove strictness by induction on the height, starting at two.

\lead{Two rows.} Write $\lambda=(b,m)$, $1\le m\le b$. Both filtered blocks in Appendix \ref{app:row} are symmetric products. In \eqref{eq:rowtest} the coefficient at $j$ is $\binom bj-(-1)^j\ge0$, and at $j=1$ it is $b+1$. The first contraction is positive whenever some nonorthogonal pair straddles the cut.

Indeed, the one-slot reduced density of a symmetric product of nonzero vectors $v_i$ has range exactly their span. The inclusion in that span is immediate. If $u$ is perpendicular to the range, contracting any one slot with $u$ gives zero by symmetry. Therefore
\[
  \left\langle\operatorname{Sym}\bigotimes_{i=1}^k v_i,\,
         (r+t u)^{\otimes k}\right\rangle
       =\prod_{i=1}^k\big(\langle v_i,r\rangle+t\langle v_i,u\rangle\big)
\]
is independent of $t\in\C$. Choose $r$ outside the finitely many orthogonal hyperplanes. The product is then a nonzero constant, so no factor can have a root. Thus $\langle v_i,u\rangle=0$ for all $i$. This also proves that the symmetric products are nonzero. Two positive reduced densities have positive trace pairing when their ranges are not orthogonal, by taking square roots. Some relabeling separates the pair, so the conjugation average in \eqref{eq:central} is strictly positive. The only reference shape is the single row. This proves the base case, including $b=m=1$.

\lead{Greater heights.} The last-row comparison in Appendix \ref{app:short} uses only shapes of height $h-1$. In the first-row comparison every reference shape of nonzero weight contains the old type of height $h-1$ and has height at most $h-1$. Hence either comparison transmits the strict inequality from height $h-1$. In the remaining region, $E>0$ since the rescaling factors are positive. In \eqref{eq:smallE} the comparison stops at degree $\lfloor n/2\rfloor$, and the very next exponential term is positive. The same strictness at $E_0$ persists under the dilation in Theorem \ref{th:close}.

Finally a normalized character is a convex combination of normalized irreducible characters with weights proportional to their dimensions counted with multiplicity. Only a direct sum of trivial representations can attain equality in the case under consideration.
\end{proof}

\clearpage
\appendix
\section{The tensor reduction and the last row}\label{app:short}

We give the two tensor comparisons used above. The first moves a short last row to earlier rows. The second, proved in Appendix \ref{app:row}, exploits the correlations of a symmetric product on the first row.

\subsection{A useful form of positivity}
Write $\xi=\bigotimes_i v_i$ for Gram vectors and let $U_\pi$ permute the tensor slots. Make the ambient dimension at least $n$ by adjoining zero coordinates. If $P_\nu$ is the central isotypic projection, the group algebra idempotent gives
\[
 \langle \xi,P_\nu \xi\rangle
 =\frac{(f^\nu)^2}{n!}D_\nu(A).
\]
The possible inversion of $\pi$ in the inner product does not matter since the characters are real class functions. In particular $D_\nu(A)\ge0$. It is monotone in positive semidefinite order, since the same expression is the quadratic form of $A^{\otimes n}$ on $P_\nu(e_1\otimes\cdots\otimes e_n)$, by applying $V^{\otimes n}$ to that coordinate tensor. The tensor power is order preserving by a telescoping difference. Thus for the scaled Gram $H$ of Section 5,
\[
 D_\nu(A)=e^L D_\nu(H)\le e^L D_\nu(\I+F).
\]

More generally, if a Hermitian permutation-algebra element $C$ has nonnegative expectation on every product of vectors, then averaging its conjugates gives
\begin{equation}\label{eq:central}
 \sum_{\nu\vdash n} f^\nu\Tr_{[\nu]}(C)\,D_\nu(A)\ge0 .
\end{equation}
If the original expectation vanishes on orthogonal frames, the coefficients sum to zero by taking $A=\I$. A comparison with just one negative coefficient then bounds the corresponding score by a convex average of the others. For a fixed $A$ choose a violation of least height, if any. It cannot be a single row. A comparison of this kind with all other nonzero terms of smaller height gives a contradiction.

\subsection{A matched swap of two strips}
A horizontal strip is a skew diagram with at most one cell in each column. Let $B/G,V/B$ be horizontal $k$-strips with contents $Y,X$ respectively. In $[V]$ fix a tableau on $G$, require intermediate shape $B$ and symmetrize the two successive blocks of $k$ labels. By the Pieri rule this gives a line. For a unit vector $v$ on it write $Z(X,Y)=\langle v,Wv\rangle$ with $W$ swapping the blocks by any matching. The value is independent of the matching. Write a prime on a diagram for its transpose in this appendix. Then
\begin{equation}\label{eq:swap}
 (-1)^k\sum_{V/B\text{ horizontal }k} f^V Z(X,Y)D_{V'}(A)\ge0
\end{equation}
with coefficient sum zero. Indeed on the tensor impose the transposed initial and intermediate types by central projections and alternate the two $k$-blocks. These projections commute. Their product $P$ preserves the product structure across the cut immediately before the last block. Thus $PWP$ has nonnegative product expectation, since the swap gives the trace of a product of two positive reduced densities. It is zero on orthogonal frames because the label sets on the two sides are disjoint. Twisting by the sign character changes the alternating projections to symmetric ones and the matching to $(-1)^k W$. The trace on $[V']$ is $(-1)^k f^G Z(X,Y)$. This proves \eqref{eq:swap} by \eqref{eq:central}.

Write $P_Y(t)=\prod_{y\in Y}(t-y)$ and put
\[
 b_y=\prod_{j\in Y\setminus\{y\}}\frac{y-1-j}{y-j},\qquad
 G_Y(z)=\frac{P_Y(z+1)}{P_Y(z)},\qquad
 A_y^Y(z)=\frac{b_y G_Y(z)}{z+1-y}.
\]
Use the rational functions after cancellation. The row intervals in $Y$ are separated by at least one missing integer, by interlacing. Thus $b_y$ is zero except at the starts $y$ of the intervals, where it is positive. In $G_Y$ each interval $[v,u]$ contributes just $(z+1-v)/(z-u)$. The only possible poles of $G_Y$ and the $A_y^Y$ are the ends $u$. No fresh content is such an end. Indeed the fresh cell is below the old one if their contents agree, and must be exactly one row down and one column right by interlacing. The old strip then also contains its right neighbor. Deleting a start creates no new end.

For every $z\in X$ we claim
\begin{equation}\label{eq:elim}
 Z(X,Y)=\sum_{y\in Y} A_y^Y(z)Z(X\setminus\{z\},Y\setminus\{y\}),\qquad
 Z(\varnothing,\varnothing)=1 .
\end{equation}
The right side is interpreted by iteration if the smaller strips no longer give a legal tableau.

\lead{One missing factor.} Number the old labels $1,\ldots,k$ locally, and use the Jucys--Murphy elements $J_i$ with all earlier labels included. Denote the first old content projection by $P_y$ and put $q_y=\|P_yv\|^2$. On every tableau path in the old strip the product $\prod_i(t-J_i)$ has eigenvalue $P_Y(t)$. Subtract the product at $t-1$ and telescope. The term missing factor $i$ has factors at $t-1$ before $i$ and at $t$ after it. These $k$ terms have equal expectation in $v$. Indeed the transposition $s=(i,i+1)$ fixes $v$, commutes with the other factors, and satisfies $sJ_{i+1}=J_i s+1$. Thus in expectation $t-J_{i+1}$ can be replaced by $t-1-J_i$ between the common factors. Taking the term missing the first factor gives
\[
 P_Y(t)-P_Y(t-1)=k\sum_{y\in Y} q_y P_{Y\setminus\{y\}}(t).
\]
Evaluation at $t=y$ gives $kq_y=b_y$. Division by $P_Y(t)$ at $t=z+1$ also gives the rational identity $\sum_y A_y^Y(z)=G_Y(z)-1$.

\lead{One matched pair.} Choose any last fresh content $z$ with $r_z=\|Q_zv\|^2>0$, where $Q_z$ fixes that last content. Such a choice exists. Given $B$, the old and fresh tableau paths carry separate symmetric projections. Thus $\|P_y Q_zv\|^2=q_y r_z$. Choose $W$ pairing the first old label $a$ with the last fresh label $b$. Write $T_y=\langle P_y v,WQ_z v\rangle$ and $t=Z(X,Y)$. Projecting $Wv$ back to type $B$ gives $tv$ by the one-dimensional Pieri condition, since the two block symmetries and the tableau on $G$ are retained. As $Q_z$ preserves type $B$, $\sum_y T_y=r_z t$.

Write $Z_y$ for the smaller swap in \eqref{eq:elim}. Splitting $J_b$ gives
\[
 (z+1-y)T_y=b_y r_z (Z_y+t).
\]
The part against the initial labels conjugates through $W$ to $J_a$ and contributes $yT_y$. The old block gives $k$ equal terms since $Q_zv$ is symmetric in the old labels and $P_yv$ in the fresh labels. The term at $a$ has $W(ab)$, which fixes the endpoints and commutes with both content projections. It gives $q_y r_z Z_y$ on the selected branch. Finally the earlier fresh labels act as $kP_{\rm sym}-\I$ on $Q_zv$ by symmetric insertion. The fresh symmetric projection sends $Q_zv$ to $r_zv$ by Pieri, giving $kq_y r_z t-T_y$ from this part. When $b_y=0$, $T_y=0$ as well.

For each start $y$ multiply by the cancelled function $G_Y(z)/(z+1-y)$ and sum. The left side is $G_Y(z) r_z t$ and the term containing $t$ on the right is $(G_Y(z)-1)r_z t$. This proves \eqref{eq:elim} for the chosen legal step, even at a zero of $G_Y$.

\lead{Why elimination order is free.} For a start $y$ and any $j\ne y$ still in $Y$, cancellation gives
\[
 A_j^{Y\setminus\{y\}}(w)=A_j^Y(w)
 +\frac{b_j^{Y\setminus\{y\}}}{(j-y)b_y^Y}\,A_y^Y(w),
\]
where superscripts specify the set used for $b$. This follows by substituting $G_{Y\setminus\{y\}}(w)=G_Y(w)(w-y)/(w+1-y)$ and $b_j^Y=b_j^{Y\setminus\{y\}}(j-1-y)/(j-y)$. In the two-step expansion the correction multiplies $A_y^Y(z)A_y^Y(w)$, symmetric in $z,w$. The other terms $A_y^Y(z)A_j^Y(w)$ pair with their reversals, since the residual set omits the same two entries. Both identities extend to the permitted arguments by cancellation. Adjacent interchanges therefore preserve the answer. Induction from a legal last cell at each step proves the formula in every order.

\subsection{Removing a last row shorter than the height}
Suppose $\lambda$ has height $h$ and last row $p<h$. Write $\lambda'=(h^p,\tau)$ and
\[
 B_j=(h^{p-j},(h-1)^j,\tau),\qquad 0\le j\le p .
\]
Start at $B_p$ and take for $Y$ the bottom cells of its rightmost $p$ columns. The removals are legal. All have row at least $p$ and column at most $h-1$. For each child $V/B_p$ of width $h-1$, consider common columns of the fresh additions and these removals. In any equal-height run of columns they form a prefix of the removed columns. Eliminate them from left to right in the run. Each time the added cell has content $y-1$ at the current start $y$ of its run and gives just the factor $-1$. All remaining additions are in columns strictly to the left of the remaining removals, so their contents are less than every remaining $y-1$. Every nonzero $A_y^Y$ is then negative. Therefore the starting coefficient including $(-1)^p$ is positive for every such child.

At a general stage $B_j$ each child that uses column $h$ contains the distinguished cell $(p-j+1,h)$, of content $z_j=h-p+j-1>\max Y$. All $A_y^Y(z_j)$ at starts are positive. Removing this cell from the fresh strip and including it in the background identifies these children precisely with those at $B_{j-1}$ whose fresh strip omits column $h$. For $j>1$ the new old strip is obtained by deleting a start $y$ from $Y$. It is still a legal removal since the distinguished cell is above row $p$. Add the corresponding multiples $A_y^Y(z_j)$ of \eqref{eq:swap} at $B_{j-1}$. The common children cancel by \eqref{eq:elim} and the alternating prefactor. Continue down each branch to $j=1$. The sole remaining negative coefficient is at $B_0=\lambda'$, by the positive final one-cell factor and the minus sign. The positive children from the start have height $h-1$ after transposition. The zero coefficient sum makes this a convex comparison. Consequently a violation of least height must satisfy $\lambda_h\ge h$.

\section{The first row and the contraction inequality}\label{app:row}
Let $\lambda=(b,\beta)$ have height $h\ge2$, $b\ge h$, $s=h-1$, and $m=|\beta|$. Filter the first $m$ slots to type $\beta$ and the last $b$ slots to the symmetric power. These commuting projections leave a product across the cut. For nonzero projections normalize the factors, averaging the old density over old permutations, and denote the resulting factors by $\rho$ and $gg^*$. For a density matrix $R_j$ denotes reduction to $j$ slots. Set
\[
 B_0=1,\qquad B_j=\binom mj\Tr(R_j(\rho)R_j(gg^*)) .
\]
Terms beyond the number of available slots vanish. Equivalently one sums over subsets of $j$ old slots before averaging. These quantities are nonnegative. All ensuing expectation comparisons are homogeneous when the original norms are restored, including the case of a zero projection.

\subsection{One exchange polynomial, two spectra}
For $a$ old slots and $r$ fresh ones write $J_i=\sum_{j<i}(ji)$ and set
\[
 F_{a,r}(t)=\prod_{i=1}^r(t-J_{a+i}),\qquad
 E_{a,r}(t;y,f)=\langle y\otimes f,F_{a,r}(t)(y\otimes f)\rangle .
\]
For $y$ of type $\mu$ and $f$ symmetric, the spectral rows are $\nu/\mu$ horizontal of size $r$ by Pieri. The scalar on each row is $\prod_{e\in\nu/\mu}(t-c_e)$ by the ordinary tableau eigenvalues. The weight is $\|P_\nu(y\otimes f)\|^2$.

\lead{Closing the fresh slots.} Use pure powers $u^{\otimes r},v^{\otimes r}$ on the two sides, $c=\langle u,v\rangle$, $T_i=|v\rangle\langle u|$ on old slot $i$ and $N=\sum_i T_i$. Closing the last slot contributes $(t-r+1)c\,\I-N$. Indeed, the last Jucys factor commutes with the preceding algebra, so can act first. Each earlier fresh swap fixes the fresh input and an old swap contracts to $T_i$. Induction gives the whole compressed operator
\[
                    \prod_{i=0}^{r-1}((t-i)c\,\I-N).
\]
For $M_j=\sum_{|I|=j}\prod_{i\in I}T_i$ one has $NM_j=jc M_j+(j+1)M_{j+1}$, since $T_i^2=cT_i$. Hence, for unit $y,f$,
\begin{equation}\label{eq:newton}
 (-1)^r E_{a,r}(r-1-z;y,f)
  =\sum_{j=0}^r\fall rj B_j\fall z{r-j}.
\end{equation}
Indeed, before setting the two fresh arguments equal, $B_j$ means $c^{r-j}\langle y,M_j y\rangle$. Multiplication of the signed product by $(z-r)c\,\I+N$ gives the induction step. Extension to arbitrary symmetric probes follows by polarization, since summing $(\sum_{i\in S}v_i)^{\otimes r}$ over subsets $S\subseteq[r]$ with signs $(-1)^{r-|S|}$ retains exactly the sum over permutations. Contracting the marked slots gives the reduced densities at the start of this appendix. Here $a,r$ replace $m,b$ in their definition.

On the original filtered space put $a=m$, $r=b$, $t=-z$. Division by $\fall{-z}b$ in the ordinary spectrum gives the expectation
\begin{equation}\label{eq:pieri}
 \frac{E_{m,b}(-z;y,g)}{\fall{-z}b}
       =\sum_{j=0}^b \frac{\fall bj}{z^{\overline j}} B_j .
\end{equation}
At $z=-b$ a child extending past column $b$ vanishes, since its first-row cell in column $b+1$ has content $b$. The only other child is $\lambda$, since one cell must be added to each of the $b$ columns. Its normalized scalar is positive. At $z=s$ the children extending to row $h$ vanish. All others have positive scalar and height at most $h-1$. Taking the difference and applying \eqref{eq:central}, we exclude a violation of least height of this shape whenever
\begin{equation}\label{eq:rowtest}
 \sum_{j=1}^b (a_j-(-1)^j) B_j\ge0,\qquad
 a_j=\fall bj/s^{\overline j}.
\end{equation}
The coefficient sum in the central comparison is zero since nonempty exchanges vanish on an orthogonal frame. The target has a nonzero trace coefficient by Pieri.

\subsection{The rotated complement as a second measurement}
Choose a $b$-dimensional subspace containing all fresh vectors and call a slot active when projected into this subspace. Resolve the old slots by active pattern. Each marked operator above is supported on the active space, with identity on unmarked slots. Thus the moments preserve these patterns. Trace out the inactive slots and resolve the active old type $\kappa$. This is valid simultaneously since each $M_j$ commutes with all old permutations. Restriction gives $\kappa\subseteq\beta$, hence width at most $b$ and height at most $s$. Work with a pure active state $y$ of type $\kappa$ on $a$ slots.

\lead{A filled rectangle.} Fit $\kappa$ in $R=(p^b)$ and put $e=bp-a$. The projection $P_R P_\kappa$ on $(\C^b)^{\otimes bp}$ uses $P_\kappa$ on the initial block. Its last $e$ slots have type $\kappa^\vee$, the rotated complement in $R$. Here is an elementary verification. In every slot of $R$ the total exchange field is $(p-b)\I$ by the unique removable corner. Read a tableau from the left and a second tableau from the right. At the dividing slot the two Jucys fields add to this total. Thus if the left shape gains a box of content $c$, the right shape loses one of content $p-b-c$. Starting with the empty shape and the full rectangle this forces the rotated complement at every step, since the removable contents are distinct. More precisely one inserts the two branching resolutions before and after moving the divider. Sandwich the total field between the left and right edge projections, so no commutation of the edges at the shared slot is needed.

Write the columns of $P_R P_\kappa$ as matrices $C_i$ with the last indices as rows and the initial indices as columns. The partial trace over the last indices is $dP_\kappa$ for some $d>0$. Indeed closing one strand of a tensor permutation removes that index from its cycle and gives a factor $b$ on a singleton. The partial trace therefore belongs to the old permutation algebra and is central there. It is supported on $\kappa$ and nonzero by branching, since the rectangle has a nonzero representation on $b$ levels. Thus $\sum_i C_i^* C_i=dP_\kappa^{\mathsf T}$. Set $y_i^\vee=C_i\bar y/\sqrt d$.

\lead{Conservation and reversal.} The one-body sum $N_{bp}$ on the rectangle equals $pc\,\I$. To see this, append one slot. Of the two possible children only the right extension fits in $b$ levels, so the new Jucys operator has eigenvalue $p$. Close the probe between $u,v$. Consequently
\[
 N_e C_i=C_i(pc\,\I-N_a^{\mathsf T}),\qquad
 \sum_i\|y_i^\vee\|^2=\|y\|^2 .
\]
The compressed product now reverses its $r$ factors under $t\mapsto p+r-1-t$. Use the matrix identity above, sum in $i$, then polarize. This gives
\begin{equation}\label{eq:holereversal}
 (-1)^r E_{a,r}(r-1-z;y,f)
       =\sum_i E_{e,r}(p+z;y_i^\vee,f).
\end{equation}
The transpose disappears because the $y_i^\vee$ use $\bar y$. This proves the mixed spectrum by ordinary branching alone.

Indeed, in each horizontal strip on $\kappa^\vee$ the additions within the first $p$ columns rotate to a removable strip of $\kappa$. For its $q$ cells the shifts $u_i=p-c_{\rm added}=b+c_{\rm removed}$ are distinct integers between $b+1-s$ and $2b-1$ when $p\le b$. Since $\kappa$ has fewer than $b$ rows, $\kappa^\vee$ has width $p$. Additions beyond $p$ are in row one and give the factors $z,z-1,\ldots,z-(r-q)+1$. Thus the right side of \eqref{eq:holereversal} is a positive mixture of
\[
                         \fall z{r-q}\prod_{i=1}^q(z+u_i).
\]
Use $p=r=b$ for the row test. It follows by equating coefficients that $B_j$ are expectations of nonnegative numbers $m_j$ on the very same mixed rows, given by the Newton expansion in Section \ref{sec:width}. Nonnegativity follows because $(z+u)\fall zi=\fall z{i+1}+(i+u)\fall zi$. Evaluation at $z=s+b-1$ and $-1$ gives the gap in \eqref{eq:rowtest} as the mean of
\[
 A-(-1)^q D,\qquad
 A=\frac{\prod_i(s+b-1+u_i)}{s^{\overline q}},\qquad
 D=\frac{\prod_i(u_i-1)}{\fall bq}.
\]
At $z=b-q$ one obtains $m_q/D=\prod_i(u_i+b-q)/(u_i-1)$. Both $A/D$ and $m_q/D$ decrease with each $u_i$, giving the two lower bounds $R_q,V_q$ of Section \ref{sec:width} at $2b-q,\ldots,2b-1$. The reference parameter $h$ in $A$ and $a_j$ may be increased to any real value at least its original value. This decreases the reference expectation in \eqref{eq:rowtest}.

For clarity the formulas with a different number $m'$ of fresh symmetric slots use $m'$ in place of the length $b$ of the products in \eqref{eq:pieri}, \eqref{eq:newton}. In the latter calculation the dimension is still $b$, so the content shifts remain $b+c(e_i)$, with $0,\ldots,m'-q-1$ as the other contents. We use this below.

\subsection{Using two reduced densities of the same state}
This step uses the actual symmetric product $g$ of the fresh Gram vectors. Fix an old active type $\kappa$, let $k=h-2$, and let $x_i=(\kappa_i'-1)_+$ for the column heights $\kappa_i'$ padded to $b$ columns. For $1\le l<q\le b$ set $m'=q-l$, $\sigma=\lfloor(b-l-1)/2\rfloor$. We claim on this active type
\begin{equation}\label{eq:contraction}
 B_q\le \binom bq\prod_{i=1}^{m'} F_i(x_i)\,B_l,\qquad
 F_i(x)=\frac{1+x/(q-i+1)}{1+x/(q+\sigma-i+1)} .
\end{equation}
The uniform upper bound $K_l^*$ of Section \ref{sec:width} results from $x_i\le k$.

\lead{Keeping $q$ colors.} Resolve the old state into tensors alternating within each of $b$ color classes. To justify this, for each coloring $c$ of the $a$ positions let $H_c$ be its stabilizer, $A_c$ the orthogonal projection onto its sign representation. Then
\[
               \sum_c |H_c| A_c=\prod_{i=1}^a (b-J_i).
\]
The coefficient of $\pi$ on both sides is $\operatorname{sgn}(\pi)b^{\#\mathrm{cycles}(\pi)}$, by counting fixed colorings or inserting labels successively. This operator is scalar positive on $\kappa$, since its width is at most $b$. All tests commute with the projections $A_c$. Thus it suffices to work with the states $A_c y$, each still of type $\kappa$.

Keep a subset of $q$ colors and trace out the others. The retained types $\nu$ are subdiagrams of $\kappa$ of width at most $q$. For the width use the same identity with $q$ colors, which vanishes on wider types, so each positive summand vanishes there. No mark can use a color twice, by symmetry against alternation. Summing over the choices of colors therefore counts a $j$-mark term exactly $\binom{b-j}{q-j}$ times for $j\le q$. We need only show
\begin{equation}\label{eq:retained}
              \binom ql B_q\le\binom bl K B_l,\qquad K=\prod_{i=1}^{m'} F_i(x_i),
\end{equation}
on each retained type, with the original fresh tensor.

\lead{A line in a branching space.} Write $d=q-l$, $M=|\nu|$, $a=M-q$, $n=a+d$. If $M<q$ or $\nu$ has width less than $q$, the $q$-mark contraction is zero by the slot count or Pieri. Otherwise the only possible initial diagram $\tau$ of size $a$ is obtained by shortening each of the $q$ columns once. Its column heights are bounded by the corresponding $x_i$.

Let $S_j$ symmetrize the last $j$ slots of the block under consideration. Write $P=P_\nu P_\tau S_q$ on $M$ slots and $L_\eta=P_\nu P_\eta S_l$ for $\eta\vdash n$. Initial-type projections act on the appropriate prefix. Define
\[
 N_\eta(t)=\frac{\prod_{e\in\eta/\tau}(t-c_e)}{\fall td},\qquad
 w_\eta=\frac{N_\eta(q)}{\binom nd}
\]
for $\eta/\tau$ horizontal, taking $w_\eta=0$ otherwise. For an old vector $y$ of type $\nu$ put $y_{\pi}=U_{\pi} y$ with $\pi$ uniform in $S_M$. Write $C_u$ for partial inner product with a symmetric $l$-slot vector $u$ on the suffix. Then
\begin{equation}\label{eq:portion}
 \E_{\pi}\|P_\eta C_u P y_{\pi}\|^2=w_\eta\,\E_{\pi}\|P_\eta C_u y_{\pi}\|^2 .
\end{equation}

Here are the details. The averaged old density commutes with the permutation algebra, so in the left expectation we can remove one $P$. Both outer restrictions can be written using $L_\eta$ since $C_u S_l=C_u$. Thus the compressed operator is $L_\eta P L_\eta$. Average the middle $P$ by conjugation in $S_n$, which leaves the expectation unchanged since $C_u$ intertwines that action. By Pieri the nonzero $L_\eta$ selects a single copy of $[\eta]$ inside $[\nu]$, and the resulting compression is scalar with value $\operatorname{reg}(L_\eta P)/\operatorname{reg}(L_\eta)$, where $\operatorname{reg}$ is the identity coefficient.

To compute it, write $D_j(t)=P_\tau S_j F_{a,j}(t)/\fall tj$ on $a+j$ positions. For $X$ in the preceding permutation algebra,
\[
        j\,\operatorname{reg}(D_j(q)X)=\operatorname{reg}(D_{j-1}(q)X)
        \qquad(1\le j\le q).
\]
In the last Jucys factor a swap with an old label cannot be canceled at the final position by a fresh permutation. The $j-1$ fresh swaps are absorbed by the symmetrizer, leaving $q-j+1$. Of the symmetrizer only the fraction $1/j$ fixing the final label contributes. This proves the identity. At $j=q$ every extension beyond column $q$ has zero eigenvalue, so $D_q(q)=N_\nu^{\rm full} P$. Dropping all $q$ slots gives $N_\nu^{\rm full}=\binom Mq f^\tau/f^\nu$, since $\operatorname{reg}(P)=f^\tau f^\nu/M!$. Dropping just $l$ slots with $X=P_\eta$ gives
\[
 q! N_\nu^{\rm full}\operatorname{reg}(L_\eta P)
      =d! N_\eta(q) f^\tau f^\eta/n!
\]
with zero right side when $\eta/\tau$ is not horizontal. Here $S_l P=P$. Dividing by $\operatorname{reg}(L_\eta)=f^\eta f^\nu/M!$ for a nonzero line gives exactly $w_\eta$. This proves \eqref{eq:portion}.

\lead{Use both reductions of the same probe.} Resolve the fresh $q$-slot reduction by taking partial inner products of the original product $g$ against a basis on the other slots. For each resulting tensor $f$ write $f=\sum_i v_i\otimes u_i$ across $d,l$, with $v_i$ orthonormal and both sides symmetric. At most $\binom bl$ terms are needed, since the right support lies in the span of the symmetrized products on the $l$-subsets of the original $b$ vectors. This follows simply by grouping the permutations according to those labels.

Set $z_{\pi}=C_f y_{\pi}$. Then $z_{\pi}$ has type $\tau$, and $C_f P y_{\pi}=z_{\pi}$. Therefore
\[
 \E_{\pi}\|z_{\pi}\|^2=\sum_{i,\eta}\E_{\pi}\langle
     P_\eta(z_{\pi}\otimes v_i), P_\eta C_{u_i}P y_{\pi}\rangle .
\]
Apply Cauchy--Schwarz first in $\pi$, use \eqref{eq:portion} to put $w_\eta$ on the first squared factor, and apply Cauchy--Schwarz in $i,\eta$. The second squared factor is $\sum_i\E_{\pi}\|C_{u_i}y_{\pi}\|^2$. For each $i,\pi$ the first squared factor, summed over $\eta$, equals
\[
 \binom nd^{-1} N(q;z_{\pi},v_i),\qquad
        N(t;z,v)=E_{a,d}(t;z,v)/\fall td.
\]
We prove below that $N(q;z,v)\le K\|z\|^2$ for a unit symmetric $v$ and $z$ of type $\tau$. Thus after canceling $\E_{\pi}\|z_{\pi}\|^2$ (the zero case is immediate) we get
\[
     \binom nd \E_{\pi}\|C_f y_{\pi}\|^2\le
              \binom bl K \sum_i\E_{\pi}\|C_{u_i}y_{\pi}\|^2 .
\]
On summing over $f$ the right uses precisely the $l$-slot reduction by orthonormality. The two averages are $B_q/\binom Mq$ and $B_l/\binom Ml$ respectively. This proves \eqref{eq:retained} since $\binom Ml\binom nd=\binom Mq\binom ql$. Summing over the color choices proves \eqref{eq:contraction}.

\lead{Bounding the remaining scalar.} Normalize $z$ as well and abbreviate $N(t;z,v)$ by $N(t)$. Put $Q=q+\sigma$. First $N(Q)\le1$. Use \eqref{eq:holereversal} with $p=q$ and $m'$ fresh slots at $z'=m'-1-Q$, dividing by $\fall{z'}{m'}$. The left side is $N(Q)$ since $\fall{m'-1-Q}{m'}=(-1)^{m'}\fall Q{m'}$. The scalar on a row with $j$ shifts is $\prod_i(Q-m'+1-u_i)/\fall Qj$. Since the shortened shape has width at most $q$, the negative factors have distinct absolute values at most $b+q+m'-2-Q\le Q$. The other factors have absolute values at most $Q-m'$. Their joint product in modulus is at most $\fall Qj$.

On the ordinary spectrum $N(p)$ has eigenvalues $\prod_i(p-c_i)/\fall p{m'}$ at $p=q,Q$ by \eqref{eq:pieri} with argument $-p$. Both are nonnegative, since an extension beyond column $p$ would include a first-row cell of content $p$. When the numerator at $q$ is nonzero the $i$th new cell in increasing column order has content at least $i-1-x_i$: its column is at least $i$ and the corresponding shortened height at most $x_i$. The ratio $(q-c)/(Q-c)$ decreases weakly with $c$. Comparing the two scalars on each ordinary child now gives $N(q)\le N(Q)\prod_{i=1}^{m'}F_i(x_i)$. This proves the required bound.

\subsection{The common column profile}\label{app:profile}
Let $d=b-q$ and $m'=q-l>d$. If the active width is less than $q$ there is no mixed row with $q$ positive shifts. Otherwise the shift of a removed column $i$ of $\kappa$ is $b+i-1-x_i$. Thus the ordered shifts are at most the last $q$ of this increasing list. Set
\[
 X=\frac1{m'-d}\sum_{i=d+1}^{m'}x_i,\quad
 P_i=h+2b+i-3,\qquad T_i=b+i-2 .
\]
The same $X$ gives
\begin{align}
 A/D&\ge\widehat R_q=R_q\prod_{i=d+1}^{m'}\frac{1-X/P_i}{1-X/T_i},
       \label{eq:profile1}\\
 B_q&\le\binom bq \widehat K_q B_l,\qquad
 \widehat K_q=\prod_{i=1}^d F_i(k)\prod_{i=d+1}^{m'}F_i(X).\label{eq:profile2}
\end{align}
In \eqref{eq:profile1} the log corrections as functions of $x_i$ are increasing convex, with derivatives at $X$ decreasing in $i$. Use their tangents at $X$ and rearrangement on the decreasing heights, ignoring the nonnegative corrections at $i>m'$. In \eqref{eq:profile2} the log factors in \eqref{eq:contraction} are increasing concave with derivatives at $X$ increasing in $i$. The tangent argument reverses. These bounds justify the common-type corrections in Section \ref{sec:width}.

\section{Distinct lower moments for wide shapes}\label{app:ends}\label{app:wide}

We complete the first-row comparison. Write $b$ for the width and use the notation of Section \ref{sec:width}, in particular \eqref{eq:tailratio}.
Suppose $h\ge25$ and $h/b\le c=.37$, so $b\ge68$. Raise the reference height to $cb$ in $A,a_l,R_j,k$ and the profile bounds. Here $k=cb-2$. The key is to assign a different lower moment to each upper index that might need a correction.

\lead{Where a correction is needed.} Put $L(v)=v\log v$, $L(0)=0$, and
\[
 H(t)=L(c+3)-L(c+3-t)-L(1-t)-L(2)+L(2-t)-L(c+t)+L(c).
\]
Then $\log R_q\ge b H(q/b)$. In the ratio for $R_{j+1}/R_j$ replacing $((c+3)b-3-j)/(2b-2-j)$ by $((c+3)b-j)/(2b-j)$ only decreases the quotient, as does replacing $cb-1+j$ in the denominator by $cb+j$. The remaining logs form the left sum for the decreasing derivative
\[
 H'(v)=\log\left(\frac{c+3-v}{c+v}\frac{1-v}{2-v}\right).
\]
This comparison includes $q=b$ by continuity of $H$. At $q=\lfloor.96b\rfloor$ we have $q/b\in[.9,.96]$ where $H$ is decreasing. Hence $H(q/b)\ge H(.96)>.0103$ by \eqref{eq:lograt}, using $\log(.04)=\log(.64)-4\log2$. Since $68(.0103)>\log2$ and $R_1\ge2$, log concavity gives $R_j\ge2$ for $1\le j\le .96b$.

\lead{An injective choice.} For every $q>.96b$ through $b$, take
\[
 d=b-q,\qquad l=\lfloor b/3\rfloor+d,\qquad
 x=d/b,\quad r=l/b,\quad z=X/b .
\]
Here $d<q-l$, and $X$ is the average in Appendix \ref{app:profile} for this pair. We have $x\in[0,.04]$, $r\in[.32,.375]$ and $z\in[0,.37]$. On the active type add to the comparison
\[
 \frac12\sum_{q>.96b} a_l
 \left(\frac{m_q}{\binom bq\widehat K_q}-m_l\right) .
\]
By \eqref{eq:profile2} this cannot increase the expectation. Since the $l$ are distinct, at least $A/2$ remains on every row. The empty row loses nothing. For a row of index $q>.96b$, retain just its own positive correction. After division by $D$, the two positive contributions are at least half the sum of
\[
                   \widehat R_q,\qquad
                   \frac{V_q a_l}{\binom bq\widehat K_q}.
\]
Thus it suffices that their product be at least one.

\lead{One cross ratio.} For $v>0$, $s,u\ge0$ put
\[
 C(v;s,u)=1+\frac{su}{v(v+s+u)}
          =\frac{1+u/v}{1+u/(v+s)},\qquad
 J(s,u;a,p)=\int_a^p\log C(v;s,u)\dd v.
\]
The primitive is $L(v+u)-L(v)-L(v+s+u)+L(v+s)$. Write $a=(1-r)/2$ and set
\begin{align*}
 S&=J(1+c,z;1+x-z,2-x-r-z),\\
 K&=J(a,c;1-2x,1-x)+J(a,z;r,1-2x),\\
 W&=L(c)-L(c+r)-L(1-r),\quad E=-L(x)-L(1-x),\\
 V&=L(2+x)-L(1+2x)-L(2)+L(1+x).
\end{align*}
We claim the log of the product is bounded below by $b$ times
\begin{equation}\label{eq:widegap}
                  G=H(1-x)+S+W+V-E-K .
\end{equation}

For $W$ use the left sum for $\log((1-v)/(c+v))$ from $0$ to $r$, dropping the favorable $-1$ in each denominator $cb-1+i$ of $a_l$. For $V$, reverse the product defining $V_q$. Its factors $(b+2d+j)/(b+d-1+j)$, $0\le j<q$, are at least $1+x/(1+x+j/b)$. The left sum of their lower logarithms gives $bV$. The binomial theorem at probabilities $x,1-x$ gives $\log\binom bq\le bE$, including $x=0$.

Each $F_i(Y)$ in $\widehat K_q$ equals $C((q-i+1)/b;\sigma/b,Y/b)$ with $\sigma/b\le a$. The function $C$ increases in both increments and decreases in $v$. Raising the first increment to $a$ and the second to $c$ for the first $d$ columns gives right sums, hence $\log\widehat K_q\le bK$.

For $S$, take $y=(i-1)/b$, $v=1+y-z$ and $e=1/b$. Each correction factor in \eqref{eq:profile1} is $C(v-e;1+c-e,z)\ge C(v;1+c,z)$. Indeed on clearing denominators the required sign is that of
\[
 ez\big[(1+c-v)(v+1+c+z)+2(1+c)(v-e)\big]\ge0
\]
using $.63\le v\le2$, $e\le.02$ and $0\le z\le.37$. The lower factors give a left sum, proving the claim.

\lead{One quadratic bound on the entire box.} For $y,s>0$,
\[
 \frac{3(y-s)^2}{2(2s+y)}
 \le L(y)-y\log s-(y-s)
 \le \frac{(y-s)^2}{6}\left(\frac2s+\frac1y\right).
\]
For instance write the middle expression as $(y-s)^2\int_0^1(1-v)/(s+v(y-s))\dd v$ and use Jensen's inequality and the secant of the reciprocal.

For reproducibility, expand \eqref{eq:widegap} using the displayed primitive, collecting equal affine arguments first. The terms at $x$ cancel. For each remaining $L(y)$ use the tangent point $s=y(.02,.35,.10)$ in variables $(x,r,z)$. For a positive coefficient use the lower bound, replacing $y$ in its denominator by its box maximum and $\log s$ by $-U(1/s)$ from \eqref{eq:lograt}. Round both constants multiplying $(y-s)^2$ and $y$ down to six decimal places. For a negative coefficient use the upper bound with the box minimum, $U(s)$ and upward rounding. The term $+L(r+z)$ uses $s=.45$, maximum $.745$, log bound $-.798509$ and quadratic coefficient $.911854$.

Writing $u=x-.02$, $v=r-.35$, $w=z-.10$, addition gives
\begin{align*}
 G\ \ge\ &.00725991-.003472u+.014811v-.003684w\\
 &-1.169426u^2-2.09652525v^2+.174807w^2\\
 &-.129988uv-.31176uw+.435156vw .
\end{align*}
This exceeds $.003$ using $|u|\le.02$, $|v|\le.03$ and completing the square in $w$ (its linear coefficient has modulus below $.024$). This proves the wide comparison.

Together with Appendix \ref{app:short} and Proposition \ref{prop:width}, this gives all the shape hypotheses in Theorem \ref{th:close} for a violation of least height.
\phantomsection\pdfbookmark[1]{Verification and sources}{verification}
\section*{Verification and sources}
\lead{Scope.} The acting group throughout is the whole symmetric group. The argument allows complex Hermitian inputs of every rank. The formal statement also includes the empty matrix. The conjecture for characters of arbitrary subgroups and the assertion about all eigenvectors of the Schur power matrix are separate questions.

\lead{Checking the statement.} The accompanying Lean~4 project gives both row-ordered sums in \texttt{OrdinaryLieb.lieb\_irreducible}. Its only hypotheses are the algebraic data of a complex representation on a finite label set, irreducibility and positive semidefiniteness of the matrix. The complex order asserts that the difference is real and nonnegative. The supplement proves the two directions of Corollary~\ref{cor:equality} in \texttt{OrdinaryLieb.lieb\_equality\_iff}. It uses the full inequality as an input.

\begingroup\small
\begin{center}
\begin{tabular}{@{}lp{.62\linewidth}@{}}
\toprule
Part of this paper & Selected module names in the accompanying source\\
\midrule
Growth and conditioning & \texttt{Duality}, \texttt{Master}, \texttt{Feedback}, \texttt{ExteriorFeedback}\\
Gaussian projection and trial & \texttt{Projection}, \texttt{TwoRemoval}, \texttt{OneTrial}, \texttt{LargeEnergy}\\
Character estimates & \texttt{Region}, \texttt{WalkBound}, \texttt{ColorProduct}, \texttt{WindowDominance}\\
Last and first rows & \texttt{MatchFormula}, \texttt{LastRow}, \texttt{BosonTransfer}, \texttt{ProductFilter}\\
Uniform width bounds & \texttt{EntropyGap}, \texttt{ResidualTangent}, \texttt{HeightBands}, \texttt{AllWidths}\\
Assembly and equality & \texttt{Dominance}, then \texttt{OneSite}, \texttt{FixedHeight}, \texttt{AllEquality}\\
\bottomrule
\end{tabular}
\end{center}
\par\endgroup
\lead{What was checked.} The main library builds with \href{https://github.com/leanprover-community/mathlib4/tree/a7bad5ae42e320dcf36ebf887120108d5239c727}{Mathlib} and \href{https://github.com/TauCetiProject/TauCeti/tree/c7c4564a2d2b8569c6b0b754ab2de02515355909}{TauCeti}. The audit allows only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Lean replayed the exported proof in a fresh environment and \href{https://github.com/ammkrn/nanoda_lib}{Nanoda} checked it separately. These checks apply to formal statements. The exposition uses some shorter arguments, including highest vectors in Section~11 where the formal proof uses hives.

\lead{Background.} For the history and formulations see I.~M.~Wanless, \href{https://arxiv.org/abs/2202.01867}{\emph{Lieb's permanental dominance conjecture}}. For earlier work on ordinary immanants and the first row see Y.~Li, \href{https://arxiv.org/abs/2609.13412}{\emph{Lieb's Permanental Dominance Conjecture for Ordinary Immanants through Order Fifteen}}. The Gaussian translation in Section~5 was inspired by T.~Zhang, \href{https://arxiv.org/abs/2612.07595}{\emph{A solution to Chollet's permanent conjecture}}. This is a record of the argument developed from the supplied mathematical drafts. It makes no claim of priority.
\end{document}